\documentclass[10pt,a4paper]{article}
\usepackage[textwidth=386pt,textheight=610pt,hcentering,top=96pt,footskip=28pt]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}

\usepackage{amsmath,amsthm,amssymb,booktabs}
\usepackage{microtype,xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,backgrounds,fit,patterns,decorations.pathreplacing,matrix,shapes.geometric}
\usepackage{hyperref}
\definecolor{deep}{HTML}{183749}
\definecolor{sea}{HTML}{005E75}
\definecolor{bronze}{HTML}{8C4B12}
\hypersetup{pdftitle={Enormous Finite Numbers in Lean},
 pdfauthor={Brian Mingus},pdfsubject={Sixteen finite constructions and their formal comparison},
 pdfkeywords={Lean, large numbers, combinatorics, iterated functions, random walks},
 colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\N}{\mathbb{N}}
\newcommand{\rep}[2]{#1^{[#2]}}

\newcommand{\qr}{\operatorname{qr}}
\newcommand{\len}{\operatorname{len}}

\newcommand{\Term}[1]{\texttt{\small #1}}
\newcommand{\Doi}[1]{\url{https://doi.org/#1}}

\usepackage{fvextra}
\makeatletter
\def\PYG@reset{\let\PYG@it=\relax \let\PYG@bf=\relax%
    \let\PYG@ul=\relax \let\PYG@tc=\relax%
    \let\PYG@bc=\relax \let\PYG@ff=\relax}
\def\PYG@tok#1{\csname PYG@tok@#1\endcsname}
\def\PYG@toks#1+{\ifx\relax#1\empty\else%
    \PYG@tok{#1}\expandafter\PYG@toks\fi}
\def\PYG@do#1{\PYG@bc{\PYG@tc{\PYG@ul{%
    \PYG@it{\PYG@bf{\PYG@ff{#1}}}}}}}
\def\PYG#1#2{\PYG@reset\PYG@toks#1+\relax+\PYG@do{#2}}

\@namedef{PYG@tok@w}{\def\PYG@tc##1{\textcolor[rgb]{0.73,0.73,0.73}{##1}}}
\@namedef{PYG@tok@c}{\let\PYG@it=\textit\def\PYG@tc##1{\textcolor[rgb]{0.38,0.63,0.69}{##1}}}
\@namedef{PYG@tok@cp}{\def\PYG@tc##1{\textcolor[rgb]{0.00,0.44,0.13}{##1}}}
\@namedef{PYG@tok@cs}{\def\PYG@tc##1{\textcolor[rgb]{0.38,0.63,0.69}{##1}}\def\PYG@bc##1{{\setlength{\fboxsep}{0pt}\colorbox[rgb]{1.00,0.94,0.94}{\strut ##1}}}}
\@namedef{PYG@tok@k}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.00,0.44,0.13}{##1}}}
\@namedef{PYG@tok@kp}{\def\PYG@tc##1{\textcolor[rgb]{0.00,0.44,0.13}{##1}}}
\@namedef{PYG@tok@kt}{\def\PYG@tc##1{\textcolor[rgb]{0.56,0.13,0.00}{##1}}}
\@namedef{PYG@tok@o}{\def\PYG@tc##1{\textcolor[rgb]{0.40,0.40,0.40}{##1}}}
\@namedef{PYG@tok@ow}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.00,0.44,0.13}{##1}}}
\@namedef{PYG@tok@nb}{\def\PYG@tc##1{\textcolor[rgb]{0.00,0.44,0.13}{##1}}}
\@namedef{PYG@tok@nf}{\def\PYG@tc##1{\textcolor[rgb]{0.02,0.16,0.49}{##1}}}
\@namedef{PYG@tok@nc}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.05,0.52,0.71}{##1}}}
\@namedef{PYG@tok@nn}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.05,0.52,0.71}{##1}}}
\@namedef{PYG@tok@ne}{\def\PYG@tc##1{\textcolor[rgb]{0.00,0.44,0.13}{##1}}}
\@namedef{PYG@tok@nv}{\def\PYG@tc##1{\textcolor[rgb]{0.73,0.38,0.84}{##1}}}
\@namedef{PYG@tok@no}{\def\PYG@tc##1{\textcolor[rgb]{0.38,0.68,0.84}{##1}}}
\@namedef{PYG@tok@nl}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.00,0.13,0.44}{##1}}}
\@namedef{PYG@tok@ni}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.84,0.33,0.22}{##1}}}
\@namedef{PYG@tok@na}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.44,0.63}{##1}}}
\@namedef{PYG@tok@nt}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.02,0.16,0.45}{##1}}}
\@namedef{PYG@tok@nd}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.33,0.33,0.33}{##1}}}
\@namedef{PYG@tok@s}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.44,0.63}{##1}}}
\@namedef{PYG@tok@sd}{\let\PYG@it=\textit\def\PYG@tc##1{\textcolor[rgb]{0.25,0.44,0.63}{##1}}}
\@namedef{PYG@tok@si}{\let\PYG@it=\textit\def\PYG@tc##1{\textcolor[rgb]{0.44,0.63,0.82}{##1}}}
\@namedef{PYG@tok@se}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.25,0.44,0.63}{##1}}}
\@namedef{PYG@tok@sr}{\def\PYG@tc##1{\textcolor[rgb]{0.14,0.33,0.53}{##1}}}
\@namedef{PYG@tok@ss}{\def\PYG@tc##1{\textcolor[rgb]{0.32,0.47,0.09}{##1}}}
\@namedef{PYG@tok@sx}{\def\PYG@tc##1{\textcolor[rgb]{0.78,0.36,0.04}{##1}}}
\@namedef{PYG@tok@m}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.63,0.44}{##1}}}
\@namedef{PYG@tok@gh}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.00,0.00,0.50}{##1}}}
\@namedef{PYG@tok@gu}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.50,0.00,0.50}{##1}}}
\@namedef{PYG@tok@gd}{\def\PYG@tc##1{\textcolor[rgb]{0.63,0.00,0.00}{##1}}}
\@namedef{PYG@tok@gi}{\def\PYG@tc##1{\textcolor[rgb]{0.00,0.63,0.00}{##1}}}
\@namedef{PYG@tok@gr}{\def\PYG@tc##1{\textcolor[rgb]{1.00,0.00,0.00}{##1}}}
\@namedef{PYG@tok@ge}{\let\PYG@it=\textit}
\@namedef{PYG@tok@gs}{\let\PYG@bf=\textbf}
\@namedef{PYG@tok@ges}{\let\PYG@bf=\textbf\let\PYG@it=\textit}
\@namedef{PYG@tok@gp}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.78,0.36,0.04}{##1}}}
\@namedef{PYG@tok@go}{\def\PYG@tc##1{\textcolor[rgb]{0.53,0.53,0.53}{##1}}}
\@namedef{PYG@tok@gt}{\def\PYG@tc##1{\textcolor[rgb]{0.00,0.27,0.87}{##1}}}
\@namedef{PYG@tok@err}{\def\PYG@bc##1{{\setlength{\fboxsep}{\string -\fboxrule}\fcolorbox[rgb]{1.00,0.00,0.00}{1,1,1}{\strut ##1}}}}
\@namedef{PYG@tok@kc}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.00,0.44,0.13}{##1}}}
\@namedef{PYG@tok@kd}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.00,0.44,0.13}{##1}}}
\@namedef{PYG@tok@kn}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.00,0.44,0.13}{##1}}}
\@namedef{PYG@tok@kr}{\let\PYG@bf=\textbf\def\PYG@tc##1{\textcolor[rgb]{0.00,0.44,0.13}{##1}}}
\@namedef{PYG@tok@bp}{\def\PYG@tc##1{\textcolor[rgb]{0.00,0.44,0.13}{##1}}}
\@namedef{PYG@tok@fm}{\def\PYG@tc##1{\textcolor[rgb]{0.02,0.16,0.49}{##1}}}
\@namedef{PYG@tok@vc}{\def\PYG@tc##1{\textcolor[rgb]{0.73,0.38,0.84}{##1}}}
\@namedef{PYG@tok@vg}{\def\PYG@tc##1{\textcolor[rgb]{0.73,0.38,0.84}{##1}}}
\@namedef{PYG@tok@vi}{\def\PYG@tc##1{\textcolor[rgb]{0.73,0.38,0.84}{##1}}}
\@namedef{PYG@tok@vm}{\def\PYG@tc##1{\textcolor[rgb]{0.73,0.38,0.84}{##1}}}
\@namedef{PYG@tok@sa}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.44,0.63}{##1}}}
\@namedef{PYG@tok@sb}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.44,0.63}{##1}}}
\@namedef{PYG@tok@sc}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.44,0.63}{##1}}}
\@namedef{PYG@tok@dl}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.44,0.63}{##1}}}
\@namedef{PYG@tok@s2}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.44,0.63}{##1}}}
\@namedef{PYG@tok@sh}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.44,0.63}{##1}}}
\@namedef{PYG@tok@s1}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.44,0.63}{##1}}}
\@namedef{PYG@tok@mb}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.63,0.44}{##1}}}
\@namedef{PYG@tok@mf}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.63,0.44}{##1}}}
\@namedef{PYG@tok@mh}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.63,0.44}{##1}}}
\@namedef{PYG@tok@mi}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.63,0.44}{##1}}}
\@namedef{PYG@tok@il}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.63,0.44}{##1}}}
\@namedef{PYG@tok@mo}{\def\PYG@tc##1{\textcolor[rgb]{0.25,0.63,0.44}{##1}}}
\@namedef{PYG@tok@ch}{\let\PYG@it=\textit\def\PYG@tc##1{\textcolor[rgb]{0.38,0.63,0.69}{##1}}}
\@namedef{PYG@tok@cm}{\let\PYG@it=\textit\def\PYG@tc##1{\textcolor[rgb]{0.38,0.63,0.69}{##1}}}
\@namedef{PYG@tok@cpf}{\let\PYG@it=\textit\def\PYG@tc##1{\textcolor[rgb]{0.38,0.63,0.69}{##1}}}
\@namedef{PYG@tok@c1}{\let\PYG@it=\textit\def\PYG@tc##1{\textcolor[rgb]{0.38,0.63,0.69}{##1}}}

\def\PYGZus{\char`\_}

\def\PYGZca{\char`\^}
\def\PYGZam{\char`\&}
\def\PYGZlt{\char`\<}
\def\PYGZgt{\char`\>}

\makeatother

\definecolor{pale}{HTML}{F2F6F7}
\definecolor{sand}{HTML}{FCF4E8}
\definecolor{wire}{HTML}{62818E}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{21D2}{\ensuremath{\Rightarrow}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb N}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\land}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\lor}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{27E8}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27E9}{\ensuremath{\rangle}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{2218}{\ensuremath{\circ}}
\DeclareUnicodeCharacter{2209}{\ensuremath{\notin}}
\DeclareUnicodeCharacter{03A3}{\ensuremath{\Sigma}}
\DeclareUnicodeCharacter{2295}{\ensuremath{\oplus}}
\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\topic}[2]{\clearpage\section{#2}\label{n:#1}}
\newcommand{\opening}[2]{\phantomsection\addcontentsline{toc}{section}{#1}\section*{#1}\label{#2}}
\newcommand{\pagenav}[4]{\hyperref[n:#1]{\strut\(#1\)}&\hyperref[n:#1]{#2}&#3&#4&\pageref{n:#1}\\}
\tikzset{plot/.style={>=Stealth,font=\small,draw=deep,text=deep,thick},
 card/.style={draw=sea,fill=pale,inner sep=5pt,align=center,minimum height=8mm},
 gold/.style={draw=bronze,fill=sand,inner sep=5pt,align=center,minimum height=8mm},
 flow/.style={draw=sea,-{Stealth[length=2mm]},line width=.75pt},
 trace/.style={draw=bronze,-{Stealth[length=2mm]},line width=.85pt},
 detail/.style={font=\footnotesize,align=center,text=deep},
 lbl/.style={font=\footnotesize\sffamily,align=center,text=sea}}

\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{2081}{\ensuremath{{}_{1}}}
\begin{document}
\begin{center}
{\LARGE\bfseries Enormous Finite Numbers in Lean\par}
\vspace{1em}
{\large Brian Mingus\par}
\vspace{.35em}
Cognatory, LLC, Denver, Colorado, USA\\[2pt]
\href{mailto:brian@cognatory.com}{brian@cognatory.com}
\end{center}
\medskip
\begin{abstract}
We construct sixteen finite integers \(A_1,\ldots,A_{16}\) in pursuit of successive size records. In Mathlib's level-zero set universe, the first exceeds every natural number uniquely defined by a parameter-free formula of quantifier rank below \(2^{512}\), regardless of formula length. Each subsequent integer exceeds the result of applying \(x\mapsto x\uparrow^{x-2}x\) to its predecessor as many times as the predecessor itself. None of the sixteen definitions uses another integer in the sequence as an input. The constructions give exact answers to problems in combinatorics, computation and probability, including the minimum number of equally likely outcomes needed to sample a joint distribution exactly. We formalize all sixteen definitions in Lean and prove the growth bound for each of the fifteen successive pairs. Each formalization spans at least 1,000 lines of Lean, with nearly 20,000 devoted to \(A_{16}\), the largest integer in the sequence. We observe that frontier large language models can easily construct even larger numbers.
\end{abstract}
\smallskip
\noindent{\small\textbf{Keywords.} Lean, formal verification, extremal combinatorics, iterated functions, exact sampling.\par}

\opening{From a line of lamps to random walks}{intro}
How many configurations can a line of lamps display? In the first construction the count itself sets the clock for the next round. After 64 ticks the count exceeds every natural number that a parameter-free formula of quantifier rank below \(2^{512}\) can name in Mathlib's level-zero set universe.

The eighth integer counts the states required to recognize a language. The sixteenth is the minimum size of a uniform sample space that reproduces the joint return history of a family of random walks. A single walk in that family has a return probability whose reduced denominator already exceeds \(A_{15}\).

To see the scale of one step, take \(x=A_1\). Place \(x-2\) Knuth arrows between two copies of \(x\). Use the result as the next operand on both sides, again taking two fewer arrows than the operand. Even after \(A_1\) steps the result falls short of \(A_2\). The same rule applies to every successive pair.

\par\bigskip
\noindent{\large\bfseries Comparison numbers}\par
\begin{center}
\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrr@{}}
\toprule
Number & Lean comparison & LoC & Page\\
\midrule
\hyperref[treepage]{Friedman's three-color trees} & \(\mathrm{TREE}(3)\) & 7,436 & \pageref{treepage}\\
\hyperref[bbbpage]{Beeping Busy Beaver} & \(\mathrm{BBB}(1000)>\mathrm{TREE}(3)\) & 938 & \pageref{bbbpage}\\
\hyperref[rayopage]{Rayo's number in \Term{ZFSet.\(\{\)0\(\}\)}} & \(R>\mathrm{BBB}(1000)\) & 712 & \pageref{rayopage}\\
\bottomrule
\end{tabular*}
\end{center}
\noindent{\footnotesize In both tables, LoC counts physical lines of Lean source for each implementation and its proofs, including comments and blank lines. Shared modules are excluded.\par}
\medskip
\noindent The \hyperref[guide]{sixteen constructions} begin with \hyperref[n:1]{lamps on a line} on p.~\pageref{n:1}. Lean verifies \(A_1>R\). Theorem~\ref{main} establishes \(A_{i+1}>A_i\) for each successive pair.

\clearpage
\opening{The constructions and their order}{guide}
Fix the universe hierarchy and one interpretation of classical choice throughout. The order of the sixteen integers holds for every such interpretation. In particular, several choices can satisfy the same condition in Sections~\ref{n:14} and~\ref{n:15}.

\begin{center}
\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rllrr@{}}
\toprule
\(i\)&Construction&Quantity \(A_i\)&LoC&Page\\
\midrule
\pagenav{1}{Lamps on a line}{Configuration count at tick 64}{8,133}
\pagenav{2}{Sensitive bits}{Shattering dimension}{2,900}
\pagenav{3}{Signal bank}{Least common memory}{4,149}
\pagenav{4}{Rooks}{Maximum placement}{2,339}
\pagenav{5}{Forbidden distances}{Chromatic number}{1,258}
\pagenav{6}{Permitted swaps}{Order of a permutation group}{2,011}
\pagenav{7}{Binary merges}{Least copying cost}{1,307}
\pagenav{8}{Ticket reader}{Number of distinguishable states}{1,578}
\pagenav{9}{Committees}{Maximum committee count}{1,533}
\pagenav{10}{Rectangle flips}{Minimum number of flips}{1,532}
\pagenav{11}{Triangle-free graphs}{Maximum number of edges}{1,347}
\pagenav{12}{Subsequences}{Longest admissible sequence}{1,718}
\pagenav{13}{Branching recursion}{Value of a well-founded tree}{2,040}
\pagenav{14}{Interacting functions}{Final population value}{8,016}
\pagenav{15}{Universal simulation}{Encoded halting history}{6,153}
\pagenav{16}{Random walks}{Least size of an exact sample space}{18,755}
\bottomrule
\end{tabular*}
\end{center}

\begin{theorem}\label{main}
The sixteen constructions define finite integers in strictly increasing order,
\[
                     A_{i+1}>A_i\qquad(i=1,\ldots,15).
\]
\end{theorem}

\noindent\textbf{Quantitative bounds.}
Write \(\rep f k\) for \(k\) iterations of \(f\), with \(\rep f0\) the identity. Set
\[
 H_0(a,b)=ab,\qquad H_{r+1}(a,b)=\rep{H_r(a,\cdot)}{b}(1).
\]
Thus \(H_1\) is exponentiation and \(H_2\) is tetration. In Knuth's notation~\cite{knuth}, \(H_r(a,b)=a\uparrow^r b\) for \(r\ge1\). For \(x\ge4\), put
\[
 J(x)=H_{x-2}(x,x),\qquad F(x)=\rep{J}{x}(x).
\]
Both operands and the arrow count change at each step. We prove
\begin{equation}\label{eq:growth}
 A_1>\rep{F}{30}\!\bigl(2^{2^{64}}\bigr),\qquad
 A_{i+1}>F(A_i)\quad(i=1,\ldots,15).
\end{equation}

\clearpage
\opening{What the bounds measure}{meaning}
Suppose that a language has \(m\) pairwise distinguishable prefixes. Every deterministic recognizer must keep at least \(m\) states, even if its designer is free to choose any representation. In Section~\ref{n:8} we give a language with exactly \(A_8\) distinguishable prefix classes. A fixed-width encoding of those states needs at least \(\lceil\log_2 A_8\rceil\) bits.

The other kind of lower bound concerns the description of the answer itself. Even an arbitrarily long formula fails to name \(A_8\) if its quantifiers are nested too shallowly. We establish this bound for \(A_1\) and transfer it to the other fifteen integers by order. The two bounds concern different resources, the amount of memory used during recognition and the logical depth needed to specify the answer.

\head{The language}
Interpret membership and equality in Mathlib's \Term{ZFSet} at Lean universe level zero~\cite{mathlib}. It represents sets by well-founded trees modulo extensional equality. Quantifiers range over the whole structure. Universe level zero limits the types used to index branches, with no finite bound on their size or on the height of a tree. A formula can have different truth values in different set universes, so we use the same one for both \(R\) and the depth bound. Represent \(n\) by the von Neumann ordinal \(\bar n=\{\bar j:n>j\}\). A formula \(\varphi(x)\) with exactly one free variable \emph{names} \(n\) when it holds at \(\bar n\) and nowhere else in the structure. No parameters are allowed. Bound variables are indexed by their binders.

A formula's quantifier rank measures the deepest nesting of quantifiers on any one branch of its syntax tree. Atomic formulas have rank zero. In the language with equality, membership, negation, conjunction and existential quantification the remaining clauses are
\[
\begin{aligned}
 r(\neg\varphi)&=r(\varphi),\\
 r(\varphi\land\psi)&=\max\{r(\varphi),r(\psi)\},\\
 r(\exists y\,\varphi)&=1+r(\varphi).
\end{aligned}
\]
A conjunction may therefore have arbitrarily many conjuncts of small rank without increasing the depth. A bound on depth alone leaves infinitely many candidate formulas.

\head{The benchmark}
Let \(\mathcal N_d\) be the set of natural numbers named by formulas of rank strictly below \(d\). Fix \(D=2^{512}\). We will show that \(\mathcal N_D\) is finite and that its least strict upper bound \(B\) satisfies
\[
               A_1>2^{\,2^{\,2^B}} .
\]
The bound depends on the set structure and on the language just specified. The Lean definitions use higher types, including functions on spaces of sets, to construct the numbers.
\clearpage
\opening{Why a bound on depth suffices}{depth}
A well-founded tree represents the set of the sets represented by its children. Every element of the chosen model has such a representative. Write \(S_n\) for the tree with immediate subtrees \(S_j\) for \(n>j\). It represents \(\bar n\).

For a finite tuple of trees \(\mathbf t\), record equality and membership of the represented sets in a matrix \(C_0(\mathbf t)\). Define
\[
 C_{d+1}(\mathbf t)=
 \bigl(C_0(\mathbf t),\ \{C_d(u,\mathbf t):u\text{ a tree}\}\bigr).
\]
At every fixed depth and tuple length there are only finitely many possible colors. The assertion holds for matrices. In the induction step the second component is a subset of a finite set of colors at the next tuple length.

\begin{lemma}\label{colors}
Assignments with equal \(C_d\) agree on formulas of rank at most \(d\) whose free variables are among the coordinates of the tuple.
\end{lemma}
\begin{proof}
The matrix settles the atomic formulas. Negation and conjunction preserve agreement. For an existential formula, prepend a tree representing a value that satisfies the formula. Equality of the sets of extension colors gives a matching tree for the second assignment. Apply induction to the body at depth \(d-1\). Reversing the roles of the assignments gives the converse. This is the extension argument of Ehrenfeucht--Fra\"iss\'e games~\cite{libkin}.
\end{proof}

Let \(I_d\) consist of indices \(j\) at which \(C_d(S_j)\) occurs for the first time in the sequence of singleton colors. The integer
\[
                    M(d)=\sum_{j\in I_d}2^j
\]
is finite. Suppose that a formula of rank below \(d\) names \(n\). Then \(n+1\in I_d\). Indeed, if \(S_j\) with \(j\le n\) had the same color as \(S_{n+1}\), extending the latter by \(S_n\) would force a matching extension of \(S_j\). By Lemma~\ref{colors}, the matching tree must represent \(\bar n\). Its membership in \(\bar j\) would imply \(j>n\).

The map \(n\mapsto n+1\) embeds all numbers named below rank \(D\) in the finite set \(I_D\). Their least strict upper bound \(B\) therefore exists. The empty set has a name of rank one. Hence \(B>0\). Since \(B-1\) has a name and \(0\in I_D\), we have \(M(D)>2^B\). The lamp construction will realize \(M(D)\) as the response of a single channel.
\clearpage
\phantomsection\addcontentsline{toc}{section}{Comparison numbers}
\newcommand{\benchmark}[2]{\phantomsection\addcontentsline{toc}{subsection}{#1}\section*{#1}\label{#2}}
\renewcommand{\thefigure}{\Alph{figure}}
\renewcommand{\theHfigure}{benchmark.\arabic{figure}}
\benchmark{Friedman's three-color trees}{treepage}
Write \(T=\mathrm{TREE}(3)\) for Friedman's maximum length of a sequence of three-labeled trees~\cite{friedman}.

\head{The sequence}
Start at position one. The tree in position \(i\) is a nonempty rooted tree with at most \(i\) vertices. Give each vertex one of three colors. In the ancestor order, the meet \(u\wedge v\) is the deepest common ancestor of \(u\) and \(v\).

An earlier tree may never embed into a later one. An embedding is an injection \(h\) that preserves colors and satisfies
\[
                  h(u\wedge v)=h(u)\wedge h(v).
\]
It can skip intermediate vertices, and the root need not map to the root.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot,x=1cm,y=1cm,
 vertex/.style={circle,inner sep=0pt,minimum size=5.8mm,font=\scriptsize\bfseries},
 va/.style={vertex,fill=sea,text=white},vb/.style={vertex,fill=bronze,text=white},
 vc/.style={vertex,fill=deep,text=white}]
\draw[wire] (-1,-.95)--(0,.42)--(1,-.95);
\node[va] at (0,.42){A};
\node[vb] at (-1,-.95){B};
\node[vc] at (1,-.95){C};
\draw[wire] (6.7,1.34)--(6.7,.42)--(5.5,-.95);
\draw[wire] (6.7,.42)--(7.3,-.27)--(7.9,-.95);
\node[vc] at (6.7,1.34){C};
\node[va] at (6.7,.42){A};
\node[vb] at (5.5,-.95){B};
\node[va] at (7.3,-.27){A};
\node[vc] at (7.9,-.95){C};
\foreach \x/\y in {6.7/.42,5.5/-.95,7.9/-.95}{\draw[bronze,line width=.8pt] (\x,\y) circle (.37cm);}
\draw[flow] (1.58,.02)--(4.91,.02) node[midway,above=4pt,detail]{preserve the meet};
\node[lbl] at (0,-1.63){earlier tree};
\node[lbl] at (6.7,-1.63){image in the later tree};
\end{tikzpicture}
\caption{A forbidden pair. Letters denote colors. The outlined vertices reproduce the earlier tree even though one edge has become a path and the image starts below the root.}
\end{figure}

\head{Why a maximum exists}
At each position there are finitely many choices up to isomorphism. If there were legal sequences of unbounded length, finite branching would give an infinite legal sequence. Kruskal's tree theorem rules this out~\cite{kruskal}.

\head{Naming the maximum}
The \href{https://github.com/mingusb/enormous-numbers/blob/3ae53e1d8f72b61b929ff41770213d866b5e9f18/comparisons/Benchmarks/TreeNumber.lean\#L120}{Lean formula} \Term{bad} asserts the existence of a legal sequence of a given length. The formula \Term{top} requires a natural number, a sequence of that length and the absence of a longer one.
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{top}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{SetFormula}\PYG{+w}{ }\PYG{o}{:=}\PYG{+w}{ }\PYG{n+nb+bp}{.}\PYG{n}{conj}\PYG{+w}{ }\PYG{o}{(}\PYG{n+nb+bp}{.}\PYG{n}{eq}\PYG{+w}{ }\PYG{l+m+mi}{0}\PYG{+w}{ }\PYG{l+m+mi}{0}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n+nb+bp}{.}\PYG{n}{conj}\PYG{+w}{ }\PYG{n}{natF}
\PYG{+w}{  }\PYG{o}{(}\PYG{n+nb+bp}{.}\PYG{n}{conj}\PYG{+w}{ }\PYG{n}{bad}\PYG{+w}{ }\PYG{o}{(}\PYG{n+nb+bp}{.}\PYG{n}{neg}\PYG{+w}{ }\PYG{o}{(}\PYG{n+nb+bp}{.}\PYG{n}{ex}\PYG{+w}{ }\PYG{o}{(}\PYG{n+nb+bp}{.}\PYG{n}{conj}\PYG{+w}{ }\PYG{o}{(}\PYG{n+nb+bp}{.}\PYG{n}{mem}\PYG{+w}{ }\PYG{l+m+mi}{1}\PYG{+w}{ }\PYG{l+m+mi}{0}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n+nb+bp}{.}\PYG{n}{conj}\PYG{+w}{ }\PYG{n}{natF}\PYG{+w}{ }\PYG{n}{bad}\PYG{o}{)}\PYG{o}{)}\PYG{o}{)}\PYG{o}{)}\PYG{o}{)}\PYG{o}{)}
\PYG{k+kn}{theorem}\PYG{+w}{ }\PYG{n}{rank19}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{qr}\PYG{+w}{ }\PYG{n}{top}\PYG{+w}{ }\PYG{n+nb+bp}{=}\PYG{+w}{ }\PYG{l+m+mi}{19}\PYG{+w}{ }\PYG{o}{:=}\PYG{+w}{ }\PYG{k}{by}\PYG{+w}{ }\PYG{n}{decide}\PYG{+w}{ }\PYG{n+nb+bp}{+}\PYG{n}{kernel}
\end{Verbatim}

Here \Term{natF} restricts the variable to natural numbers. Lean checks rank 19 and a length of \(44{,}406\) symbols. The translation preserves truth and the sole free variable. The \hyperref[searchmachine]{machine} on pp.~\pageref{searchmachine}--\pageref{treecompiler} encodes the trees by their colors and parent indices.

\clearpage
\benchmark{The 1,000-state Beeping Busy Beaver}{bbbpage}
A machine can run forever and still emit a final signal. Aaronson asks how late that signal can occur in Section~5.10 of~\cite{frontier}. 
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{theorem}\PYG{+w}{ }\PYG{n}{treeComparison}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{BBB}\PYG{+w}{ }\PYG{l+m+mi}{1000}\PYG{+w}{ }\PYG{n+nb+bp}{\PYGZgt{}}\PYG{+w}{ }\PYG{n}{TREE3}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{n}{TreeTape}\PYG{n+nb+bp}{.}\PYG{n}{Equivalence}\PYG{n+nb+bp}{.}\PYG{n}{beaverTree}
\end{Verbatim}
\head{What counts as a beep}
The machine starts in state 1 on a two-way infinite tape of zeros~\cite{rado,frontier}. For each state and each bit, the table specifies a halt or a write, a move one square left or right, and a next state. Designate one working state \(b\). A step that exits \(b\) emits a beep, even when it halts or returns to \(b\). Number the steps from one. If the machine beeps a positive finite number of times, its score is the step of the last beep. Infinitely many beeps give an infinite score, which is excluded. A silent run supplies no last exit.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot,x=1cm,y=1cm]
\draw[flow] (.15,0)--(11.2,0);
\foreach \x/\t in {1.15/s_1,2.6/s_2,4.6/s_{k-1}}{
 \draw[sea,thick] (\x,-.10)--(\x,.32);
 \node[above,text=sea] at (\x,.33){\(\t\)};
}
\node at (3.58,.48){\(\cdots\)};
\draw[bronze,very thick] (6.45,-.12)--(6.45,.46);
\node[above,text=bronze] at (6.45,.46){\(s_k=t+1\)};
\draw[decorate,decoration={brace,amplitude=4pt},sea] (6.84,.24)--(10.83,.24) node[midway,above=5pt]{\footnotesize no further beeps};
\node[detail] at (3.10,-.52){exits from the marked state};
\node[detail,text=bronze] at (6.45,-.52){last exit};
\node[detail] at (9.28,-.52){time may continue};
\end{tikzpicture}
\caption{The score is \(s_k\), the time of the final exit. The number of exits \(k\) and the running time can both differ from this score.}
\end{figure}

\head{Locating the last exit}
The maximum over all tables with \(n\) working states and all choices of \(b\) is \(\mathrm{BBB}(n)\). Only finite last exits enter the maximum. The \href{https://github.com/mingusb/enormous-numbers/blob/3ae53e1d8f72b61b929ff41770213d866b5e9f18/comparisons/Benchmarks/CitedMachines.lean\#L71}{Lean history} at time \(t\) records the configuration just before step \(t+1\).
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{signal}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{T}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Trace}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{b}\PYG{+w}{ }\PYG{n}{t}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:=}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{T}\PYG{+w}{ }\PYG{n}{t}\PYG{o}{)}\PYG{n+nb+bp}{.}\PYG{n}{live}\PYG{+w}{ }\PYG{n+nb+bp}{=}\PYG{+w}{ }\PYG{n}{true}\PYG{+w}{ }\PYG{n+nb+bp}{∧}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{T}\PYG{+w}{ }\PYG{n}{t}\PYG{o}{)}\PYG{n+nb+bp}{.}\PYG{n}{state}\PYG{+w}{ }\PYG{n+nb+bp}{=}\PYG{+w}{ }\PYG{n}{b}
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{last}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{T}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Trace}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{b}\PYG{+w}{ }\PYG{n}{t}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{n}{signal}\PYG{+w}{ }\PYG{n}{T}\PYG{+w}{ }\PYG{n}{b}\PYG{+w}{ }\PYG{n}{t}\PYG{+w}{ }\PYG{n+nb+bp}{∧}\PYG{+w}{ }\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{u}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{signal}\PYG{+w}{ }\PYG{n}{T}\PYG{+w}{ }\PYG{n}{b}\PYG{+w}{ }\PYG{n}{u}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{u}\PYG{+w}{ }\PYG{n+nb+bp}{≤}\PYG{+w}{ }\PYG{n}{t}

\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{exitTime}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{M}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Machine}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{b}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{k}{if}\PYG{+w}{ }\PYG{n}{h}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n+nb+bp}{∃}\PYG{+w}{ }\PYG{n}{t}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{last}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{history}\PYG{+w}{ }\PYG{n}{M}\PYG{o}{)}\PYG{+w}{ }\PYG{n}{b}\PYG{+w}{ }\PYG{n}{t}\PYG{+w}{ }\PYG{k}{then}\PYG{+w}{ }\PYG{n}{choose}\PYG{+w}{ }\PYG{n}{h}\PYG{+w}{ }\PYG{n+nb+bp}{+}\PYG{+w}{ }\PYG{l+m+mi}{1}\PYG{+w}{ }\PYG{k}{else}\PYG{+w}{ }\PYG{l+m+mi}{0}
\end{Verbatim}

\head{The last exit as a property of the run}
A final exit at step \(t+1\) is determined by the state at time \(t\) and the absence of any later visit while the machine is active. The run itself can continue indefinitely. In Aaronson's three-state example, Lean verifies the last beep at step 55 and proves that the machine then remains in its unmarked state \(C\) forever. The theorem \Term{Cited.bbbMaximum} shows that the implementation maximizes exactly the finite last exits.

\clearpage
\benchmark{Rayo's number}{rayopage}
Rayo's formal entry in the Big Number Duel~\cite{rayo} sets a limit on the length of a description. Write \(R\) for the least natural number greater than every natural number with an eligible name in \Term{ZFSet.\(\{\)0\(\}\)}. Changing the set universe can change which numbers the formulas name. 
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{theorem}\PYG{+w}{ }\PYG{n}{r\PYGZus{}bbb}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{R}\PYG{+w}{ }\PYG{n+nb+bp}{\PYGZgt{}}\PYG{+w}{ }\PYG{n}{BBB}\PYG{+w}{ }\PYG{l+m+mi}{1000}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{n}{SetCoding}\PYG{n+nb+bp}{.}\PYG{n}{rayoBBB}
\end{Verbatim}
\head{Which formulas count}
Use equality, membership, negation, conjunction and existential quantification. A name has one free variable and specifies exactly one object, a natural number. Each quantifier ranges over all sets in the structure on p.~\pageref{meaning}. In the formal entry the formula must use \emph{fewer} than \(10^{100}\) symbols. Each variable occurrence counts once, and parentheses count. The least natural number greater than every value so named is \(R\).

Rayo's satisfaction test quantifies over every relation satisfying the five clauses for these symbols. Structural induction shows that every such relation agrees with recursive evaluation. The latter satisfies all five clauses, so the test is equivalent to evaluation. Lean checks this equivalence in \Term{Duel.sat\_iff}. Replacing bound variables by the positions of their binders leaves finitely many formulas within the limit.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot,x=1cm,y=1cm]
\node[card,minimum width=1.15cm] (a) at (0,.75){\(P\)};
\node[card,minimum width=1.15cm] (b) at (0,-.75){\(Q\)};
\node[gold,minimum width=2.1cm] (c) at (3.1,0){\(P\land Q\)};
\node[card,minimum width=5cm] (d) at (8.15,.75){\(\len(P)+\len(Q)+3\)};
\node[card,minimum width=5cm] (e) at (8.15,-.75){\(\max\{\qr(P),\qr(Q)\}\)};
\draw[flow] (a.east)--(c.north west);
\draw[flow] (b.east)--(c.south west);
\draw[trace] (c.east)--(4.85,0)|-(d.west);
\draw[trace] (4.85,0)|-(e.west);
\node[lbl,above=1pt] at (d.north){symbol count};
\node[lbl,below=1pt] at (e.south){quantifier rank};
\end{tikzpicture}
\caption{Conjunction adds the lengths of both formulas and three more symbols. Its quantifier rank is the larger of the two ranks.}
\end{figure}

The \href{https://github.com/mingusb/enormous-numbers/blob/3ae53e1d8f72b61b929ff41770213d866b5e9f18/comparisons/Benchmarks/RankRayoModel.lean\#L96}{Lean count} assigns three symbols to an atomic formula. An existential quantifier adds four for the quantifier, its variable and two parentheses.
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{symbols}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{RayoForm}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{ℕ}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n+nb+bp}{.}\PYG{n}{mem}\PYG{+w}{ }\PYG{n+nb+bp}{..}\PYG{+w}{ }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n+nb+bp}{.}\PYG{n}{eq}\PYG{+w}{ }\PYG{n+nb+bp}{..}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{l+m+mi}{3}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n+nb+bp}{.}\PYG{n}{neg}\PYG{+w}{ }\PYG{n}{p}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{symbols}\PYG{+w}{ }\PYG{n}{p}\PYG{+w}{ }\PYG{n+nb+bp}{+}\PYG{+w}{ }\PYG{l+m+mi}{3}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n+nb+bp}{.}\PYG{n}{conj}\PYG{+w}{ }\PYG{n}{p}\PYG{+w}{ }\PYG{n}{q}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{symbols}\PYG{+w}{ }\PYG{n}{p}\PYG{+w}{ }\PYG{n+nb+bp}{+}\PYG{+w}{ }\PYG{n}{symbols}\PYG{+w}{ }\PYG{n}{q}\PYG{+w}{ }\PYG{n+nb+bp}{+}\PYG{+w}{ }\PYG{l+m+mi}{3}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n+nb+bp}{.}\PYG{n}{ex}\PYG{+w}{ }\PYG{n}{p}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{symbols}\PYG{+w}{ }\PYG{n}{p}\PYG{+w}{ }\PYG{n+nb+bp}{+}\PYG{+w}{ }\PYG{l+m+mi}{4}
\end{Verbatim}

\head{Two names within the limit}
The formula for the latest beep uses \(208{,}900\) symbols (p.~\pageref{beeppage}). The one for the maximum length of a sequence of trees uses \(44{,}406\) (p.~\pageref{treepage}). Both counts include every expanded definition. The length of a particular name does not determine how large its value is.

\head{Length and depth}
The length counts every occurrence of a symbol. The quantifier rank counts only the quantifiers on a longest nested path. For example, a conjunction of two formulas of rank \(d\) still has rank \(d\), regardless of how often the conjunction is repeated.
\clearpage
\benchmark{Naming the last beep}{beeppage}
A single formula describes a complete run in the language of sets. A run can be infinite. Its description needs just one transition law and a quantifier over time.

\head{The tape and the clock}
Define zero as the empty set and write \(S(i,j)\) for
\(\forall v\,\bigl(v\in j\leftrightarrow(v=i\lor v\in i)\bigr)\).
A natural number belongs to every set that contains zero and is closed under \(S\). This defines \(\omega\), since \(\omega\) itself is such a set. A chain of 1,000 successors from zero defines the set \(N\) of working states. Encode every binary relation as a set of Kuratowski pairs \(\{\{a\},\{a,b\}\}\).

Quantify over sets recording when the machine is live, when it reads a one, and which state it occupies at each time. Require a unique state in \(N\) at every time. Two further relations \(L(t,k)\) and \(P(t,k)\) record the ones to the left and right of the head, respectively, with \(k=0\) nearest the head. Initially the machine is live in state zero, and every bit is zero.

\head{The transition law}
For each read bit, quantify over three subsets of states indicating halt, write one and move right, and a relation giving exactly one target in \(N\) per state. Only the restrictions of these sets to the indicated domains matter. A live right move writes \(w\), enters its target and sets the new scanned bit to \(P(t,0)\). For every \(k\in\omega\) require
\[
 L(t+1,0)=w,\qquad L(t+1,k+1)=L(t,k),\qquad P(t+1,k)=P(t,k+1).
\]
Here a relation denotes its truth bit. For a left move, interchange \(L\) and \(P\) in these equations and read \(L(t,0)\). A halt resets the tape and state to zero and leaves the machine inactive forever.

\head{The final exit}
Let \(E(t,b)\) mean that at time \(t\) the machine is live in state \(b\). For some table and run as above the formula \(\mathrm{Last}(x)\) requires
\[
 \exists b\in N\;\exists t\in\omega\;
 \bigl(S(t,x)\land E(t,b)\land
       \forall u\in\omega\, (u>t\ \Longrightarrow\ \neg E(u,b))\bigr).
\]
A genuine run supplies all the required sets, since its relations are subsets of finite products of \(\omega\). Conversely, induction on \(t\) forces every recorded bit and state to agree with the run of the chosen table. Thus the possible \(x\) are precisely the positive final exit times. There are finitely many tables and marks, and marking the initial state of a machine that halts immediately gives \(x=1\).

\head{The name}
Require \(x\in\omega\), \(\mathrm{Last}(x)\), and the absence of a natural \(y\) with \(y>x\) and \(\mathrm{Last}(y)\). This names the maximum uniquely. Lean checks that the expanded formula has rank 25, one free variable and \(208{,}900\) symbols. 

\clearpage
\setcounter{figure}{0}
\renewcommand{\thefigure}{\arabic{figure}}
\renewcommand{\theHfigure}{\arabic{figure}}

\topic{1}{Lamps on a line}
The configuration count encodes the bound on names from p.~\pageref{depth}.
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{theorem}\PYG{+w}{ }\PYG{n}{a1\PYGZus{}r}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{A}\PYG{+w}{ }\PYG{l+m+mi}{1}\PYG{+w}{ }\PYG{n+nb+bp}{\PYGZgt{}}\PYG{+w}{ }\PYG{n}{R}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{n}{RayoBound}\PYG{n+nb+bp}{.}\PYG{n}{allSixteen}\PYG{+w}{ }\PYG{l+m+mi}{1}\PYG{+w}{ }\PYG{o}{(}\PYG{k}{by}\PYG{+w}{ }\PYG{n}{decide}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{k}{by}\PYG{+w}{ }\PYG{n}{decide}\PYG{o}{)}
\end{Verbatim}

Let \(L\) be a finite line of sites. A site \(f\) carries \(k(f)\) lamps. Choose a set of occupied sites with no two consecutive. At each occupied site choose any subset of lamps to light, including the empty subset. Different occupied sets give different configurations. Let \(Z(L)\) count the configurations. Equivalently, this is the weighted independent set sum on a path~\cite{weitz}, with weight \(2^{k(f)}\) at \(f\).

\head{A decomposition at the first site}
If \(f\) is empty, the rest of the line is unrestricted. If \(f\) is occupied, its \(2^{k(f)}\) choices leave the next site empty. With \(\operatorname{tail}(\varnothing)=\varnothing\), the two disjoint cases give
\[
 Z(\varnothing)=1,\qquad
 Z(fL)=Z(L)+2^{k(f)}Z(\operatorname{tail}L).
\]

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot,x=1cm,y=1cm]
\node[card,minimum width=1cm] (f) at (.7,0) {\(f\)};
\node[card,minimum width=1cm] (g) at (2,0) {\(g\)};
\node[card,minimum width=1.8cm] (r) at (3.7,0) {\(R\)};
\draw[wire] (f)--(g) (g)--(r);
\draw[decorate,decoration={brace,amplitude=4pt},sea] (1.5,.52)--(4.6,.52) node[midway,above=5pt] {\(L\)};
\draw[flow] (4.95,0) -- (5.3,0) |- (5.85,.73);
\draw[trace] (5.3,0) |- (5.85,-.73);
\node[card,anchor=west,minimum width=2.8cm] at (5.95,.73) {\(f\) empty};
\node[gold,anchor=west,minimum width=2.8cm] at (5.95,-.73) {\(f\) occupied\\[-1pt]\footnotesize \(g\) empty};
\node[anchor=west] at (9,.73) {\(Z(gR)\)};
\node[anchor=west] at (9,-.73) {\(2^{k(f)} Z(R)\)};
\end{tikzpicture}
\caption{The two branches of the count for a line beginning with \(f,g\). The lower branch consumes two sites. Its factor counts choices at \(f\) alone.}\label{fig:1}
\end{figure}

The Lean recurrence uses \Term{active} for the number of choices at an occupied site. The last two lines justify recursion on a shorter list.
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{total}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Line}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{Nat}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{o}{[]}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{l+m+mi}{1}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n}{f}\PYG{+w}{ }\PYG{n+nb+bp}{::}\PYG{+w}{ }\PYG{n}{l}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{total}\PYG{+w}{ }\PYG{n}{l}\PYG{+w}{ }\PYG{n+nb+bp}{+}\PYG{+w}{ }\PYG{n}{active}\PYG{+w}{ }\PYG{n}{f}\PYG{+w}{ }\PYG{n+nb+bp}{*}\PYG{+w}{ }\PYG{n}{total}\PYG{+w}{ }\PYG{n}{l}\PYG{n+nb+bp}{.}\PYG{n}{tail}
\PYG{n}{termination\PYGZus{}by}\PYG{+w}{ }\PYG{n}{l}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{l}\PYG{n+nb+bp}{.}\PYG{n}{length}
\PYG{n}{decreasing\PYGZus{}by}\PYG{+w}{ }\PYG{n}{all\PYGZus{}goals}\PYG{+w}{ }\PYG{n}{simp}\PYG{+w}{ }\PYG{n+nb+bp}{\PYGZlt{};\PYGZgt{}}\PYG{+w}{ }\PYG{n}{omega}
\end{Verbatim}

\head{Feedback}
A channel is a function on signals. Its numerical response to zero is \(k(f)\), with a nonnumerical response read as zero. From the line \(L_t\), prepend the constant channel returning \(Z(L_t)\), retain the old line and append all unary and ordered binary interactions of its channels. Write \(H(t)=Z(L_t)\). The clock and the first integer are
\[
 q_0=0,\qquad q_{s+1}=H(q_s),\qquad A_1=q_{64}.
\]
Each reading starts from the same eight channels. The previous reading determines how many rounds to run.

\clearpage
\opening{The lamp count as a clock}{lampclock}
Signals encode numbers, labels for types in \Term{Type 0}, values tagged by these types, pairs and ranges of families indexed in \Term{Type 1}. A range records neither order nor multiplicity.

The initial order is identity, left and right projections, successor, the values of a type, then constants for zero, the numbers and the type labels. The unary operations in order are negation, collection of \(y\) with \(f(x,y)=1\), and unique selection. Oversized collections and failed selections return zero. The binary operations are pairing, composition, forming the graph of \(y\mapsto g(x,y)\) over \(f(x)\), equality, membership and graph lookup. Within each operation use list order, lexicographic for pairs, retaining repetitions and self-pairs.

\head{Finiteness}
With \(m\) channels the next line has \(1+4m+6m^2\) sites. A family carried by a signal may be infinite. Only the finite list of sites and their numerical readings enter \(Z\). Induction on the line length, round count and clock index, in that order, gives a natural number.

\head{A lower bound}
Occupying only the new first site gives \(2^{H(t)}\) configurations. Leaving every site empty contributes another choice, so \(H(t+1)>2^{H(t)}\). Thus \(H(t)>t\), the readings increase, and \(q_{s+1}>2^{q_s}\). Since \(q_1>8\), it follows that \(q_4>2^{2^{64}}\).

The channels test equality of the colors on p.~\pageref{depth}. Encode tuples as initial segments of sequences of tree classes. Test the atomic matrix, then match extensions in both directions. A prefix meeting every singleton color determines the sum of the first-occurrence bits uniquely. The resulting channel returns \(M(D)\) within \(4{,}010{,}000\) rounds. As \(q_4\) exceeds this budget, retaining the channel and occupying its site gives
\[
 q_5>2^{M(D)}>2^{2^B},\qquad A_1>q_6>2^{2^{2^B}} .
\]
For the iteration estimate, the formal construction of channels for iteration supplies a function \(u\) with \(u(x)>x\) for \(x\ge256\) and
\[
 H(10^{110}+x)>2^{\rep J{u(x)}(x)}.
\]
The constant bounds the rounds used to build the fixed operations. Successive applications of the successor channel supply the input \(x\). The proof uses just one occupied site whose lamp count realizes the indicated iterate. For \(s\ge4\), the preceding estimates give \(q_s>10^{110}\) and \(q_{s+1}>3q_s\). Hence \(256\le x\le q_s\) implies
\[
 q_{s+2}=H(q_{s+1})\ge H(10^{110}+x)>F(x).
\]
Starting with \(x=2^{2^{64}}\) at \(s=4\), thirty applications reach \(s=64\). This proves the first inequality in~\eqref{eq:growth}.

\clearpage
\opening{Iterating the bound on definability}{moving}
The comparison with a fixed depth \(2^{512}\) admits a different strengthening. Let the numbers that formulas can name determine the depth allowed at the next stage. Keep the language and the set structure fixed throughout. For each \(d\), put
\[
 B(d)=\min\{u\in\N:\ u>n\ \text{for every }n\in\mathcal N_d\}.
\]
If no number qualifies, \(B(d)=0\). In the notation of p.~\pageref{meaning}, \(B=B(2^{512})\).

\begin{theorem}\label{iterated}
Let \(s=10\uparrow^{10}10\). Starting with \(b_0=s\), form \(b_{t+1}=B(b_t)\). Then
\[
                         A_1>2^{2^{2^{b_s}}}.
\]
\end{theorem}

\begin{proof}
Whenever \(d\le e\), each name below rank \(d\) is also available below rank \(e\). The first-occurrence argument of p.~\pageref{depth} therefore gives \(B(d)\le M(e)\). Write \(m_0=s\) and \(m_{t+1}=M(m_t)\). Induction yields \(b_t\le m_t\) for every \(t\). This argument does not require \(M\) to be increasing.

It remains to fit \(m_s\) into the line at the fifth clock reading. The channel for \(M\) works at arbitrary depth. A channel for iteration takes a function \(f\), a count \(k\) and an initial value \(z\). The channel selects the unique operator \(I\) satisfying \(I(f,0,z)=z\) and \(I(f,k+1,z)=f(I(f,k,z))\) for every \(f,k,z\). Induction on \(k\) gives uniqueness. This permits one fixed channel to apply the recursion even when \(k\) is enormous.

The verified upper bounds on the construction rounds are \(4{,}000{,}013\) for \(M\), \(10{,}500\) for iteration, and \(1{,}000{,}100\) for each copy of \(s\). Each of the three applications costs at most one further round beyond the sum for its two inputs. Hence
\[
    q_4>2^{64}>6{,}010{,}716
        =4{,}000{,}013+10{,}500+2\cdot1{,}000{,}100+3.
\]
The channel with reading \(m_s\) is present. Thus \(q_5>2^{m_s}\ge 2^{b_s}\). Exponentiating twice more gives the claimed bound at \(q_7\le q_{64}\).
\end{proof}

At every stage the variation is in quantifier depth. The distinction matters because a new predicate, for instance a predicate for truth in an earlier language, can change the set of names at a fixed depth.

\topic{2}{Sensitive coordinates of a binary tape}
A test \(p\) assigns a truth value to each infinite binary tape \(z\). A coordinate \(i\) is \emph{sensitive} at \(z\) if flipping just that bit changes the answer. Write \(S(p,z)\) for the set of such coordinates. We seek the greatest \(n\) for which there are \(n\) distinct positions on which the sets \(S(p,z)\) realize all \(2^n\) patterns. Both the test and the tape may depend on the pattern.

\head{Which tests are allowed}
A row consists of a carrier \(M:\Term{Type 2}\), a tape and a finite tuple of typed coordinates. The seven initial sorts are points of \(M\), natural numbers, truth values, and types and their tagged elements at two universe levels. Ten incidence tests inspect equality, application of a function, truth, zero, successor, a tape bit, the two type projections, the empty list and list construction. The tests act on the leading coordinates of a row.

Partition the rows by these ten answers and seven leading-sort indicators. A cut is any union of cells of this partition. At a new round retain the old sorts and add list sorts and function sorts for every ordered pair of old sorts. Retain the old cuts. For each cut, also allow existential insertion of a first coordinate of any finite sort expression, even one outside the current list, deletion of the first or second coordinate, exchange of the first two and rotation of \((x,y,z)\) to \((y,z,x)\) when present. Include the new sort indicators and again take all unions of cells determined by the answers.

After \(2^{17}\) rounds, evaluate each cut on the empty tuple and quantify existentially over \(M\). This gives a family \(\mathcal C\) of tape tests. Keep \(p\) when each tape has a finite prefix that determines the answer on every extension. The prefix length may initially depend on the tape.

\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{labels}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{p}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Test}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{z}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Tape}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{i}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{n+nb+bp}{¬}\PYG{o}{(}\PYG{n}{p}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{switchAt}\PYG{+w}{ }\PYG{n}{z}\PYG{+w}{ }\PYG{n}{i}\PYG{o}{)}\PYG{+w}{ }\PYG{n+nb+bp}{↔}\PYG{+w}{ }\PYG{n}{p}\PYG{+w}{ }\PYG{n}{z}\PYG{o}{)}

\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{realizes}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{C}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Test}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{k+kt}{Prop}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{r}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{k+kt}{Prop}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{n+nb+bp}{∃}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{p}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Test}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{z}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Tape}\PYG{o}{),}\PYG{+w}{ }\PYG{n}{C}\PYG{+w}{ }\PYG{n}{p}\PYG{+w}{ }\PYG{n+nb+bp}{∧}\PYG{+w}{ }\PYG{n}{localTest}\PYG{+w}{ }\PYG{n}{p}\PYG{+w}{ }\PYG{n+nb+bp}{∧}\PYG{+w}{ }\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{i}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n+nb+bp}{↔}\PYG{+w}{ }\PYG{n}{labels}\PYG{+w}{ }\PYG{n}{p}\PYG{+w}{ }\PYG{n}{z}\PYG{+w}{ }\PYG{n}{i}
\end{Verbatim}

\head{The integer}
Let \(A_2\) be the Vapnik--Chervonenkis dimension~\cite{vc} of the resulting family of sensitivity sets. Equivalently, \(A_2\) is the largest \(n\) for which some injection \(s:\{0,\ldots,n-1\}\to\N\) satisfies
\[
 \forall b\in\{0,1\}^n\quad \exists p,z\quad
           s(i)\in S(p,z)\ \Longleftrightarrow\ b_i=1
           \quad(i=0,\ldots,n-1),
\]
with \(p\) among the retained tests.

\clearpage
\opening{How one test realizes every labeling}{paired}
At a fixed round there are finitely many sort indicators and cuts. Indeed, \(c\) distinctions give at most \(2^c\) cells and at most \(2^{2^c}\) unions. The underlying carrier may be infinite without affecting either estimate.

For a retained test, the prefixes that determine its answer cover the space of binary tapes. If no common prefix length sufficed, prefixes with both answers still possible would form a binary tree of unbounded depth. Repeatedly choose a child with extensions of unbounded depth. The resulting tape would have no determining prefix. Thus each test has a uniform bound, and the finite family has a maximum bound. Beyond it there are no sensitive coordinates.

\head{The witness}
Write \(q(t)=q_t\) for the lamp clock. Set \(n=q(q(A_1))\). Consider the test
\[
             p_n(z)\ \Longleftrightarrow\
             \exists i\in\{0,\ldots,n-1\},\quad z_{2i}=z_{2i+1}=1.
\]
It suffices to use the even positions \(s(i)=2i\). For a prescribed labeling \(b\), put \(z_{2i}=0\) and \(z_{2i+1}=b_i\) for \(n>i\). The test is initially false. After a flip at \(2i\), only the pair indexed by \(i\) can make it true.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot,x=1cm,y=1cm]
\foreach \x/\labelx in {0/{0},2.25/{1},5.2/{i},8.5/{n-1}}{
 \draw[sea,fill=pale] (\x,0) rectangle ++(1.56,.69);
 \draw[sea] (\x+.78,0)--++(0,.69);
 \node at (\x+.39,.345){\(0\)};
 \node at (\x+1.17,.345){\(b_{\labelx}\)};
 \node[detail] at (\x+.78,1.04){pair \(\labelx\)};
}
\node at (4.52,.35){\(\cdots\)};
\node at (7.66,.35){\(\cdots\)};
\draw[trace] (5.59,-.06)--++(0,-.51);
\draw[bronze,fill=sand] (5.2,-1.38) rectangle ++(1.56,.69);
\draw[bronze] (5.98,-1.38)--++(0,.69);
\node[bronze] at (5.59,-1.03){\(1\)};
\node at (6.37,-1.03){\(b_i\)};
\node[detail,anchor=east] at (5.06,-1.03){flip position \(2i\)};
\draw[trace] (6.88,-1.03)--(7.64,-1.03);
\node[anchor=west] at (7.7,-1.03){\(\mathbf 1_{p_n}=b_i\)};
\end{tikzpicture}
\caption{Each even position reads the label stored at its right neighbor. All other pairs keep a zero in their first position.}\label{fig:2}
\end{figure}

\head{Representing the witness}
Require the carrier to be generated by five disjoint, injective encodings for numerals, types, tagged values, pairs and small families, with oversized families sent to zero. List coordinates represent successive lines. The tests express generation, the configuration counts and the clock equations. The signal carrier satisfies the constraints, and every satisfying carrier gives the same clock readings. The test for \(p_n\) is available by round \(2{,}560\), within the \(2^{17}\) allowed. Thus \(A_2\ge n\). Since \(q(A_1)\ge A_1+2\) and \(q_{A_1}\ge A_1\), the two-tick estimate of Section~\ref{n:1} gives \(n\ge q_{A_1+2}>F(A_1)\).

\topic{3}{A common feedback rule for binary signals}
A register stores \(k\) successive bits. At each step it drops the oldest bit and appends the sum modulo two of the bits in a fixed set of positions \(T\subseteq\{0,\ldots,k-1\}\). A binary stream \(p\) obeys the rule if
\[
           p(i+k)=\bigoplus_{j\in T}p(i+j)\qquad(i\ge0).
\]
We seek a single register for a family of streams, as in multisequence synthesis~\cite{synthesis}. In Lean a list specifies the taps. Repeating a tap twice cancels it. At \(k=0\) the rule generates only zeros. A stream is linear if it satisfies some such rule.

\head{The bank of signals}
Start with 22 components and the standard connectors for the initial wire types. The components provide Boolean operations, zero and successor, type and value conversions, list and function spaces, evaluation and list construction. Each connection respects its input and output types. Retain existing circuits and add every compatible composition, every pair with a common input and the connectors for the input and output types present before the round. A circuit on a pair of inputs may also return a function of the second input.

A further operation closes a feedback loop. If a circuit tests a pair \((x,y)\), one may take \(x\) to the unique \(y\) passing the test, provided such a \(y\) exists uniquely for every carrier and input. This operation permits a circuit to specify a result by a system of equations.

Run \(22^3=10{,}648\) rounds. For each circuit taking a time to a truth value, the bit at time \(i\) is one if the circuit returns true on \(i\) for some carrier \(Y:\Term{Type 2}\). Write \(\mathcal H\) for this bank. The integer \(A_3\) is the least \(k\) for which a \emph{single} list of taps generates every linear stream in \(\mathcal H\). Each stream has its own initial contents.

\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{score}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{B}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Bank}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{k}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{n+nb+bp}{∃}\PYG{+w}{ }\PYG{n}{t}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{inside}\PYG{+w}{ }\PYG{n}{k}\PYG{+w}{ }\PYG{n}{t}\PYG{+w}{ }\PYG{n+nb+bp}{∧}\PYG{+w}{ }\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{p}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{B}\PYG{+w}{ }\PYG{n}{p}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{linear}\PYG{+w}{ }\PYG{n}{p}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{plays}\PYG{+w}{ }\PYG{n}{p}\PYG{+w}{ }\PYG{n}{k}\PYG{+w}{ }\PYG{n}{t}
\end{Verbatim}

\head{Existence}
Each round produces finitely many circuits. Write \(E\) for the shift on streams. The recurrence for \(p\) says that a monic polynomial \(P(E)\) annihilates \(p\) over \(\mathbb F_2\). Choose such a polynomial for each retained stream. Their product annihilates all of them because shifts commute. Its degree is an admissible memory length, so the minimum exists.

\clearpage
\opening{The price of sharing the taps}{duet}
Fix \(n>0\). Let \(u\) have a single one at position \(n-1\), numbering from zero. Let \(v\) have a one precisely at positions \(kn-1\) for \(k=1,2,\ldots\). In blocks of length \(n\), write \(Z=0^n\) and \(P=0^{n-1}1\).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot,x=1cm,y=1cm]
\foreach \y/\id/\w in {0/u/0,-1/v/1}{
 \node[anchor=east] at (.3,\y){\(\id\)};
 \draw[draw=sea,fill=pale] (.6,\y-.34) rectangle (3.55,\y+.34);
 \node at (2.075,\y){\(0^{n-1}1\)};
 \draw[draw=sea,fill=pale] (3.7,\y-.34) rectangle (6.08,\y+.34);
 \node at (4.89,\y){\(0^{n-1}\)};
 \draw[draw=bronze,fill=sand] (6.15,\y-.34) rectangle (6.78,\y+.34);
 \node[bronze] at (6.465,\y){\(\w\)};
}
\node[detail] at (8.55,0){\(Z\quad Z\quad Z\quad\cdots\)};
\node[detail] at (8.55,-1){\(P\quad P\quad P\quad\cdots\)};
\draw[decorate,decoration={brace,amplitude=4pt},sea] (.6,.52)--(6.08,.52) node[midway,above=5pt,detail]{\(2n-1\) shared bits};
\draw[trace] (6.47,-1.94)--(6.47,-1.45);
\node[detail,anchor=east] at (6.36,-1.9){first different bit};
\end{tikzpicture}
\caption{The same initial memory and the same taps must produce the same next bit. The marked column prevents any common rule of length below \(2n\).}\label{fig:3}
\end{figure}

Each stream alone has order \(n\). A shorter register would begin with all zeros and could never produce a one. With \(n\) cells the first stream uses no taps and the second copies the oldest bit. Together they have order exactly \(2n\). The first \(2n-1\) bits agree, so any shorter common register forces identical continuations. With \(2n\) cells, copying the bit \(n\) places back works for both.

\head{Choosing the delay}
The circuit proof encodes rows of Section~\ref{n:2} in tables. It tests a proposed dimension by requiring shattering there and excluding shattering at every larger size. These conditions determine \(A_2\) uniquely. The clock equations likewise determine \(q\). To specify the delay used by the two circuits, set
\[
 U(f)(x)=\rep f{f(x)}(x),\quad V(f)(x)=(\rep U{f(x)}f)(x),\quad
 W(f)(x)=(\rep V{V(f)(x)}f)(x).
\]
Put \(a=A_2\), \(d=q(W(q\circ q)(a)+2)\) and \(n=d+1\). The outputs test \(i=d\) and \(i=d+(d+1)j\) for some \(j\in\N\), respectively. Both tests fit the available rounds. Since \(q(t)>t\) for \(t>0\), all three operations preserve the property of exceeding the input for positive inputs. Hence \(W(q\circ q)(a)\ge a\). By the two-tick estimate,
\[
             A_3\ge 2n>d\ge q(a+2)>F(a) .
\]

\topic{4}{Rooks on a board of minimal winning offers}
An offer consists of two nonnegative integers \(i,j\). A finite game decides whether the player to move can win from that offer. Mark the winning offers that cannot be decreased in one or both coordinates while remaining winning. Each game marks its own squares. Combine all the marks on one board.

\head{The games}
Start the table with the two prices. Each nonterminal node calls for a choice between two continuations or a card placed at the front of the table. Both moves pass the turn. Cards can carry types and values at four universe levels. A terminal position applies one of 63 tests to three occupied positions, allowing repetitions. The tests include equality, typing, pairing, function application and list operations. The player to move wins a terminal position exactly when the test holds.

\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{win}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Game}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{Table}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{k+kt}{Prop}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n+nb+bp}{.}\PYG{n}{inspect}\PYG{+w}{ }\PYG{n}{c}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n}{j}\PYG{+w}{ }\PYG{n}{k}\PYG{o}{,}\PYG{n}{h}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{c}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{h}\PYG{+w}{ }\PYG{n}{i}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{h}\PYG{+w}{ }\PYG{n}{j}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{h}\PYG{+w}{ }\PYG{n}{k}\PYG{o}{)}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n+nb+bp}{.}\PYG{n}{choose}\PYG{+w}{ }\PYG{n}{l}\PYG{+w}{ }\PYG{n}{r}\PYG{o}{,}\PYG{n}{h}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n+nb+bp}{¬}\PYG{n}{win}\PYG{+w}{ }\PYG{n}{l}\PYG{+w}{ }\PYG{n}{h}\PYG{+w}{ }\PYG{n+nb+bp}{∨}\PYG{+w}{ }\PYG{n+nb+bp}{¬}\PYG{n}{win}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n}{h}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n+nb+bp}{.}\PYG{n}{place}\PYG{+w}{ }\PYG{n}{g}\PYG{o}{,}\PYG{n}{h}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n+nb+bp}{∃}\PYG{+w}{ }\PYG{n}{x}\PYG{o}{,}\PYG{+w}{ }\PYG{n+nb+bp}{¬}\PYG{n}{win}\PYG{+w}{ }\PYG{n}{g}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{push}\PYG{+w}{ }\PYG{n}{x}\PYG{+w}{ }\PYG{n}{h}\PYG{o}{)}
\end{Verbatim}

With \(m\) positions available, the depth-zero stock consists of the \(63m^3\) inspections. At the next depth retain the stock, form every ordered choice between two games in it and add a card move followed by any game of the previous depth with \(m+1\) positions available. The number of game trees is finite at every depth, although a card can take infinitely many values. Use \(m=2\) and depth \(63^5\).

\head{The board}
For a game \(g\), let \(W_g\subseteq\N^2\) be its winning offers. With the product order on \(\N^2\), put
\[
               E=\bigcup_g\min W_g .
\]
The order of these two operations matters. An offer can be minimal for one game even if a cheaper offer wins a different game.

Let \(A_4\) be the maximum number of squares of \(E\) with distinct row indices and distinct column indices, the nonattacking rook condition~\cite{rooks}. Each \(\min W_g\) is finite. When its first coordinates are listed in increasing order, the second coordinates must strictly decrease. A finite union of these sets is finite, so there is an optimal rook placement.

\clearpage
\opening{A signal determines the winning boundary}{rookproof}
If a game accepts precisely the offers satisfying \(i+j\ge d\), its minimal offers are \((i,d-i)\) for \(0\le i\le d\). Their row and column indices are distinct. This one game gives \(d+1\) nonattacking rooks, regardless of what the other games mark.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot,x=1cm,y=1cm]
\fill[pale] (0,3.15)--(0,3.48)--(4.2,3.48)--(4.2,0)--(3.8,0)--cycle;
\draw[wire,line width=.55pt] (0,3.48)--(4.2,3.48)--(4.2,0);
\draw[flow] (0,0)--(4.65,0) node[right] {\(i\)};
\draw[flow] (0,0)--(0,3.94) node[above] {\(j\)};
\draw[bronze,line width=1pt] (0,3.15)--(3.8,0);
\foreach \t in {0,1,2,6,10,11,12}
 {\filldraw[draw=bronze,fill=white,line width=.85pt] (3.8*\t/12,3.15-3.15*\t/12) circle (2.1pt);}
\draw[densely dashed,wire] (1.9,0)--(1.9,1.575)--(0,1.575);
\node[below] at (1.9,0){\(i\)};
\node[left] at (0,1.575){\(d-i\)};
\node[left] at (0,3.15){\(d\)};
\node[below] at (3.8,0){\(d\)};
\node[detail] at (2.9,2.65){winning offers};
\node[detail] at (.89,.54){losing offers};
\draw[trace] (5.3,1.58)--(2.07,1.58);
\node[gold,anchor=west] at (5.42,1.58){one rook at \((i,d-i)\)\\for each \(0\le i\le d\)};
\end{tikzpicture}
\caption{The marked lattice points lie on the lower boundary of the winning region. Intermediate points are suppressed.}\label{fig:4}
\end{figure}

\head{From common taps to a price}
For each linear signal \(p\) of Section~\ref{n:3}, let \(k_p\) be the least positive \(k\) such that \(p(i+k)=p(i)\) for every \(i\ge k\). A finite register eventually revisits a state. Taking a multiple of its period at least as long as its transient proves existence. Choose a signal maximizing \(k_p\). Put \(k=k_p\) and \(m=\operatorname{lcm}(1,\ldots,k)\). Every signal repeats after \(m\) steps from time \(k\) onward, so a register of length \(k+m\) copying tap \(k\) suffices. Hence \(A_3\le k+m\).

With the carrier and input supplied, testing a circuit value at depth \(t\) costs at most \(256+128t\) moves. Cards hold intermediate values and inspections enforce the equations. Reading the signal, encoding the stream, testing the price and quantifying over the carrier bring the overhead to 25, 128, 192 and 208 moves respectively. The price circuit is available by round 3,150. It tests the least admissible \(k\), the common multiple and the threshold \(d\) on the sum. The depth is at most \(1{,}363{,}408\), within the \(63^5\) available. The threshold construction gives \(d>F(A_3)\), as derived below. Thus \(A_4\ge d+1>F(A_3)\).

\topic{5}{Forbidden distances on an infinite ruler}
Color the nonnegative integer points of a ruler. For certain positive distances \(d\), every pair \(i,i+d\) must receive different colors. The rule for forbidding a distance depends on how often a pattern recurs. This defines a distance graph~\cite{distance}.

\head{Rows and columns}
A row carries a natural number and four samples, one at each of four type levels. A sample contains types \(X,Y\), tagged values \(x:S\), \(y:T\), a function \(f:S\to T\) and a list \(L\) of elements of \(S\). Each sample supplies eight values
\[
          x,\ y,\ f,\ f(x),\ (x,y),\ L,\ x::L,\ [\,]
\]
where \([\,]\) is empty over \(X\). The eight further fields are \(X,Y,S,T,X\times Y,X\to Y,\operatorname{List}X,(S,x)\). Each pair of levels in strictly increasing order supplies two more fields by lifting \(x\) and \(X\). Equality retains the level tag. Sixteen standard columns supply the number, its successor and constants. This gives \(4\cdot16+2\binom42+16=92\) columns. The initial row has number \(d\) and lifted natural types, zero values, a constant-zero function and empty lists.

\head{Patterns}
Let \(P_0(T)\) be the equality matrix on all cells of a table \(T\), retaining their positions. For depth \(h+1\), record all the patterns obtained by adding one arbitrary row \(r\) at the front,
\[
                P_{h+1}(T)=\{P_h(r::T):r\text{ a row}\}.
\]
The function \Term{impression} uses \(m\) to restrict the matrix to the first \(m\) rows. Its last line expresses membership in the set above.
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{impression}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{m}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{a}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Table}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{h}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{o}{)}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{Print}\PYG{+w}{ }\PYG{n}{h}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{l+m+mi}{0}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{matrix}\PYG{+w}{ }\PYG{n}{m}\PYG{+w}{ }\PYG{n}{a}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n}{h}\PYG{n+nb+bp}{+}\PYG{l+m+mi}{1}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{k}{fun}\PYG{+w}{ }\PYG{n}{t}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n+nb+bp}{∃}\PYG{+w}{ }\PYG{n}{r}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{impression}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{m}\PYG{n+nb+bp}{+}\PYG{l+m+mi}{1}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{extend}\PYG{+w}{ }\PYG{n}{a}\PYG{+w}{ }\PYG{n}{r}\PYG{o}{)}\PYG{+w}{ }\PYG{n}{h}\PYG{+w}{ }\PYG{n+nb+bp}{=}\PYG{+w}{ }\PYG{n}{t}
\end{Verbatim}

Take \(P(d)\) to be the pattern at depth \(92!\) of the single initial row. Forbid \(d>0\) if the class \(\{e:P(e)=P(d)\}\) is finite. Define \(A_5\) as the smallest number of colors satisfying the rule on the entire ruler.

\head{Existence}
With a fixed number of rows there are finitely many equality matrices. Each further depth takes subsets of a finite set, so only finitely many patterns occur. The union of the finite classes is therefore finite. Choose a positive integer \(k\) greater than every forbidden distance. Coloring the ruler by residues modulo \(k\) works.

\clearpage
\opening{How one rook forces an entire palette}{rulerproof}
We give the thresholds used in the last two comparisons. Write \(q(s)=q_s\), and let \(U,V,W\) be the operations of Section~\ref{n:3}. For a transformation \(T\) of numerical functions and a transformation \(R\) of such \(T\)'s, define
\[
\begin{aligned}
 D(T)(p)(x)&=(\rep T{T(p)(x)}p)(x),\\
 S(T)(p)(x)&=(\rep D{p(x)}T)(p)(x),\\
 C(R)(T)(p)(x)&=(\rep R{p(x)}T)(p)(x).
\end{aligned}
\]
In particular \(S=C(D)\). Set \(T_4=S(S(W))\), \(T_5=C(C(S))(T_4)\), and
\[
 L_3(x)=q(W(q\circ q)(x)+2),\qquad
 L_j(x)=q(T_j(L_{j-1})(x)+2)\quad(j=4,5).
\]
Iteration preserves the inequality \(p(x)\ge x\) whenever each operation being iterated preserves it. Applying this observation at each level gives \(L_j(x)\ge q(x+2)\). Thus \(x\ge a\ge256\) implies \(L_j(x)>F(a)\) by the two-tick estimate. This proves the assertion about \(d=L_4(k+m)\) in Section~\ref{n:4}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot,x=1cm,y=1cm]
\draw[flow] (.2,0)--(11.42,0);
\foreach \t/\lab in {.62/0,1.9/1,3.18/2,8.2/{h-1},9.48/h}
  {\filldraw[fill=white,draw=sea] (\t,0) circle(2pt);
   \node[below=3pt] at (\t,0) {\(\lab\)};}
\node[fill=white] at (5.69,0){\(\cdots\)};
\draw[bronze,thick] (.62,.12) to[bend left=20] (9.48,.12);
\draw[sea] (1.9,.12) to[bend left=17] (8.2,.12);
\node[fill=white,inner sep=2pt] at (5.05,1.19){\(h=L_5(x+1)\)};
\node[detail,fill=white] at (5.05,.59){every distance from \(1\) to \(h\) is forbidden};
\end{tikzpicture}
\caption{Every pair of marked integers requires distinct colors. The first \(h+1\) marks form a clique.}\label{fig:5}
\end{figure}

An optimal placement has a rook at some \((x,y)\) with \(x+1\ge A_4\), because the rows are distinct. Let \(g\) mark this square. If \(i\le L_5(x+1)\) and \(P(j)=P(i)\), then some \((a,b)\in\min W_g\) satisfies \(j\le L_5(a+1)\). To see this, match the two rows for the offers, then two further rows for a putative cheaper offer. An extra row and at most three cell equalities implement each inspection. Games for order and the threshold use circuits from round 3,100 with a free carrier, quantified out after testing the two inputs. Matching the sets of extensions in both directions preserves winning, minimality and the threshold test. The depth suffices since \(92!>63^5+4\).

Only finitely many pairs \((a,b)\) are possible. This bounds all such \(j\), so each positive \(i\le h=L_5(x+1)\) is forbidden. Consequently \(A_5\ge h+1>F(A_4)\).

\topic{6}{The group generated by permitted swaps}
Locker \(i\) contains item \(i\) for every \(i\in\N\). A rule lists pairs of lockers whose contents may be interchanged. Discard a rule if it mentions infinitely many distinct lockers. How many different arrangements can a finite sequence of the remaining swaps produce? The permitted transpositions form the edges of a graph on the lockers~\cite{swaps}.

\head{Generating the rules}
Use ordered binary trees with typed values at the leaves. Each number has a distinguished one-leaf representation. Start with 79 binary relations on the trees. The following inventory specifies the primitive operations. Their precise graphs are given in \Term{Locks.operations}.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lr@{}}
\toprule
Relations&Count\\
\midrule
Equality, left and right subtrees, successor and numerical order&5\\
Fixed outputs, including zero and the basic types&14\\
Moving a tagged value up one level&4\\
Nine type, list, pair and function operations at each of four levels&36\\
Lifting values and types along each weakly increasing level pair&20\\
\bottomrule
\end{tabular*}
\end{center}
At each round keep the previous relations and add their converses, complements, pairwise intersections and relational compositions.
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{build}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{List}\PYG{+w}{ }\PYG{n}{Rel}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{l+m+mi}{0}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{operations}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n}{n}\PYG{n+nb+bp}{+}\PYG{l+m+mi}{1}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}
\PYG{+w}{    }\PYG{k}{let}\PYG{+w}{ }\PYG{n}{b}\PYG{+w}{ }\PYG{o}{:=}\PYG{+w}{ }\PYG{n}{build}\PYG{+w}{ }\PYG{n}{n}
\PYG{+w}{    }\PYG{n}{b}\PYG{+w}{ }\PYG{n+nb+bp}{++}\PYG{+w}{ }\PYG{n}{b}\PYG{n+nb+bp}{.}\PYG{n}{map}\PYG{+w}{ }\PYG{n}{backwards}\PYG{+w}{ }\PYG{n+nb+bp}{++}\PYG{+w}{ }\PYG{n}{b}\PYG{n+nb+bp}{.}\PYG{n}{map}\PYG{+w}{ }\PYG{n}{outside}\PYG{+w}{ }\PYG{n+nb+bp}{++}
\PYG{+w}{      }\PYG{n}{b}\PYG{n+nb+bp}{.}\PYG{n}{flatMap}\PYG{+w}{ }\PYG{o}{(}\PYG{k}{fun}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{b}\PYG{n+nb+bp}{.}\PYG{n}{flatMap}\PYG{+w}{ }\PYG{k}{fun}\PYG{+w}{ }\PYG{n}{s}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{o}{[}\PYG{n}{meet}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n}{s}\PYG{o}{,}\PYG{n}{through}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n}{s}\PYG{o}{])}
\end{Verbatim}
After \(79^{158}\) rounds, restrict the relations to the one-leaf representations of numbers. Each restricted relation supplies one rule. Applying the finiteness test after restriction allows a rule to involve infinitely many other trees without disqualifying it.

\head{Finiteness}
There are finitely many rules. All retained rules together involve a finite set of lockers. The reachable arrangements therefore form a finite permutation group, since each swap is its own inverse. Its order, counting the identity, is \(A_6\).

If every swap among the first \(n\) lockers is permitted, the group contains all \(n!\) permutations of those lockers. To realize a specified arrangement, work in increasing order of position. Swap the required item into place, leaving the earlier positions fixed. If no further locker can move, the count is exact.

\clearpage
\opening{A relation that allows every swap in a block}{swaps}
Call an index \(d\) rare if its pattern class on the ruler is finite. Let \(h\) be a numerical function. The relation
\[
       R_h(i,j)\ \Longleftrightarrow\
        \exists d\text{ rare},\quad i\le h(d+1)\ \land\ j\le h(d+1)
\]
passes the finiteness test for any \(h\). Indeed, there are only finitely many rare \(d\). Each provides a complete square of pairs.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot,x=1cm,y=1cm]
\node[card,minimum width=2.55cm] (r) at (1.45,1.27){rare indices\\[-2pt]\(d\)};
\draw[flow] (r.east)--(3.63,1.27);
\fill[pale] (3.8,0) rectangle (6.48,2.68);
\draw[sea] (3.8,0) rectangle (6.48,2.68);
\draw[wire,dashed] (3.8,0) rectangle (5.4,1.6);
\draw[wire,dashed] (3.8,0) rectangle (4.6,.8);
\node at (5.56,2.10){\(R_h\)};
\draw[decorate,decoration={brace,mirror,amplitude=3pt},sea] (3.8,-.14)--(6.48,-.14)
  node[midway,below=4pt,detail]{\(n=h(d+1)+1\)};
\draw[trace] (6.72,1.27)--(7.57,1.27);
\node[gold,anchor=west,minimum width=3.33cm] at (7.67,1.27){all permutations\\[1pt] of \(n\) lockers\\[2pt]\(n!\)};
\end{tikzpicture}
\caption{Choose a rare \(d\) maximizing \(h(d+1)\). The squares share their lower left corner. A square of side \(n\) authorizes each of the transpositions needed to realize the symmetric group on \(n\) letters.}\label{fig:6}
\end{figure}

\head{Constructing the relation}
A tree encodes the rows of a table by repeated pairing. The two projections reach its entries. The primitives give all 92 columns. Intersect two cell graphs and compose with the universal relation to project out the common value. Relational composition supplies an existential choice of a row. Taking a complement on either side of an existential test also permits universal tests. Matching extensions in both directions now tests equality of the patterns. A class is finite precisely when some natural number bounds all its members.

To specify the threshold, raise the iteration of Section~\ref{n:5} by one type level. For a transformation \(P\) acting on \(R\), put
\[
 \mathcal R(P)(R)(T)(p)(x)=(\rep P{p(x)}R)(T)(p)(x).
\]
Set \(T_6=\mathcal R(\mathcal R(C))(C(S))(T_4)\) and \(L_6(x)=q(T_6(L_5)(x)+2)\). A circuit at round 3,100 tests \(i\le L_6(j+1)\) upon quantifying over its carrier. The construction of \(R_{L_6}\) takes at most \(240+200\cdot92!+8\cdot63^5+67\) rounds, within the allowed depth.

\head{Counting}
Some rare \(d\) satisfies \(d+1\ge A_5\). Otherwise residues modulo \(A_5-1\) would color the ruler. As \(L_6(d+1)\ge q(d+3)>F(A_5)\), the square for this \(d\) gives
\[
                 A_6\ge (L_6(d+1)+1)!>F(A_5).
\]

\topic{7}{The cost of merging unit files}
A merge copies two files into a single file of their combined size. We specify a finite collection of names, put a unit file at each distinct name and minimize the total number of units copied. The integer \(A_7\) is this minimum. It is the cost of an optimal binary prefix tree with equal weights~\cite{huffman}, since a file contributes once per ancestor.

\head{How a file gets its name}
Each of three sites holds an ordered rooted tree with a color and typed value at each vertex. A one-vertex tree with the natural label \(i\) represents file \(i\). Call a nonnegative integer function of the three trees an energy. A table with columns \(u,v\) gives an energy at any ordered pair of sites \(a,b\). For trees \(s_a,s_b\), minimize the mismatch count over rows \(z\),
\[
       \min_z\bigl(\mathbf 1_{s_a\ne u(z)}+\mathbf 1_{s_b\ne v(z)}\bigr).
\]
A zero means that a single row matches both observations. Every row domain used here is nonempty, so the minimum exists even for infinite tables.

Each table with \(k\) columns contributes \(9k^2\) entries, allowing equal sites and equal columns. The tables for identity and constants, joining trees and arithmetic \((u,v,u+v,u+1,uv)\) have 15, 3 and 5 columns. At each of four levels the value, type and pair tables have 8, 6 and 4 columns. Each of ten weakly increasing level pairs has two lifting tables with two columns apiece. With the constant energy one the initial list has length
\[
  1+9\bigl(15^2+3^2+5^2+4(8^2+6^2+4^2)+20\cdot2^2\bigr)=7{,}228.
\]
At each of \(2^{7228}\) rounds, retain the old list, add all pairwise sums and truncated differences and minimize each old energy over the tree at each of the three sites in turn. Each such minimization produces a separate energy. For each final energy, list the \(i\) at which it vanishes when all three sites hold file \(i\). Discard infinite lists, then pool the rest without repetitions.

\head{Plans}
The pool is finite. A plan for a nonempty pool is a full binary tree whose leaves are the files. Each internal node charges the number of leaves below it. In Lean, \Term{files} counts those leaves.
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{copies}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Plan}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{Nat}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n+nb+bp}{.}\PYG{n}{single}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{l+m+mi}{0}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n+nb+bp}{.}\PYG{n}{fuse}\PYG{+w}{ }\PYG{n}{l}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{copies}\PYG{+w}{ }\PYG{n}{l}\PYG{+w}{ }\PYG{n+nb+bp}{+}\PYG{+w}{ }\PYG{n}{copies}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n+nb+bp}{+}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{files}\PYG{+w}{ }\PYG{n}{l}\PYG{+w}{ }\PYG{n+nb+bp}{+}\PYG{+w}{ }\PYG{n}{files}\PYG{+w}{ }\PYG{n}{r}\PYG{o}{)}
\end{Verbatim}
All costs are natural numbers and at least one plan exists. An empty pool costs zero.

\clearpage
\opening{An exact formula for the minimum}{merges}
Let \(n\) be the number of files. For \(2^d\le n\le 2^{d+1}\),
\[
                       A_7=(d+2)n-2^{d+1}.
\]
Every plan of cost \(c\) satisfies \(c+2^k\ge(k+1)n\) for every \(k\ge0\). For a leaf this follows from \(2^k\ge k+1\). For a merge and \(k=0\), the last merge alone costs \(n\). For a merge and \(k>0\), apply the inequality at \(k-1\) to each child, add, and charge \(n\) for the parent. Set \(k=d+1\) to get the claimed lower bound.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot,x=1cm,y=1cm]
\node[card,minimum width=4.35cm] (base) at (5.4,2.68) {complete tree to depth \(d\)};
\draw[flow] (4.46,2.25)--(2.57,1.48);
\draw[trace] (6.34,2.25)--(8.24,1.48);
\node[card,minimum width=4.08cm] (stay) at (2.47,1.04){\(2^d-r\) leaves unchanged};
\node[gold,minimum width=4.08cm] (split) at (8.34,1.04){split \(r=n-2^d\) leaves};
\draw[trace] (7.92,.62)--(7.04,.04);
\draw[trace] (8.76,.62)--(9.64,.04);
\foreach \x in {7.04,9.64} {\fill[bronze] (\x,0) circle (2.1pt);}
\node[detail] at (8.34,-.4){\(2r\) leaves at depth \(d+1\)};
\node[detail] at (2.47,-.4){\(2^d-r\) leaves at depth \(d\)};
\end{tikzpicture}
\caption{Each file is copied once for every edge on its path to the root. Splitting \(r\) leaves gives exactly \(n\) files and attains the lower bound.}\label{fig:7}
\end{figure}

\head{Why a large collection is unavoidable}
Encode a pair of trees by prepending the second tree to the child list of the first. Splitting off the first child reverses the operation. Zero sets of energies can now express the locker relations. Sum gives intersection. Truncating \(1-E\) at zero gives the complement of a zero set. Minimizing a sum over the middle site composes relations. Two rounds suffice for each round of the locker construction.

Let \(j\) be the largest index mentioned by a retained rule. Since no other position moves, \(A_6\le m=(j+1)!\). Define \(P_0=C\), \(P_{t+1}=\mathcal R(P_t)\), and put
\[
 T_7(p)(x)=P_{p(x)}(C(S))(T_4)(p)(x),\qquad
 L_7(x)=q(T_7(L_6)(x)+2).
\]
Orient a retained rule \(g\) so that \(g(j,w)\) holds for some \(w\). The threshold game uses a round-3,100 circuit. Intersection followed by two minimizations yields an energy vanishing at \(i\) exactly when
\[
           \exists v,w,\quad g(v,w)\ \land\ i\le L_7((v+1)!).
\]
This takes at most \(2\cdot79^{158}+5\le2^{7228}\) rounds. The catalogue is a finite union of finite initial segments and contains every file through \(L_7(m)\). The final merge alone therefore costs at least \(L_7(m)+1>F(A_6)\).

\topic{8}{The number of states needed to detect a reused ticket}
A reader sees a sequence of nonnegative integers. Its supply consists of tickets \(0,\ldots,n-1\). It accepts a sequence exactly when every ticket is valid and no ticket appears twice. Each ticket arrives on its own. The reader must know whether the sequence seen so far is valid, without consulting earlier tickets again.

The state after a prefix must determine the answer for every continuation. Identify prefixes having the same answer on every continuation~\cite{nerode}. The following definitions use \Term{Nodup} for absence of repetitions.
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{readable}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{n}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{w}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Word}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:=}\PYG{+w}{ }\PYG{n}{w}\PYG{n+nb+bp}{.}\PYG{n}{Nodup}\PYG{+w}{ }\PYG{n+nb+bp}{∧}\PYG{+w}{ }\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n+nb+bp}{∈}\PYG{+w}{ }\PYG{n}{w}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n+nb+bp}{\PYGZlt{}}\PYG{+w}{ }\PYG{n}{n}

\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{same}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{L}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Language}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{u}\PYG{+w}{ }\PYG{n}{v}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Word}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{tail}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Word}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{L}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{u}\PYG{+w}{ }\PYG{n+nb+bp}{++}\PYG{+w}{ }\PYG{n}{tail}\PYG{o}{)}\PYG{+w}{ }\PYG{n+nb+bp}{↔}\PYG{+w}{ }\PYG{n}{L}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{v}\PYG{+w}{ }\PYG{n+nb+bp}{++}\PYG{+w}{ }\PYG{n}{tail}\PYG{o}{)}
\end{Verbatim}

\head{The exact number of states}
A valid prefix determines a subset \(S\) of the supply, namely the tickets seen so far. Its valid continuations are exactly the sequences of distinct tickets outside \(S\) and inside the supply. Different orderings of \(S\) have the same continuations.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot,x=1cm,y=1cm]
\node[card,minimum width=2.6cm] (s) at (1.57,1.06){used set \(S\)};
\node[card,minimum width=2.6cm] (t) at (1.57,-.82){used set \(T\)};
\node[gold,minimum width=3.56cm] (no) at (9,1.06){rejection state};
\node[card,minimum width=3.56cm] (ok) at (9,-.82){\(T\cup\{j\}\)};
\draw[trace] (s.east)-- node[midway,above=2pt] {\(j\in S\)} (no.west);
\draw[flow] (t.east)-- node[midway,above=2pt] {\(j\notin T\)} (ok.west);
\draw[wire,dashed] (4.96,.77)--(4.96,-.52);
\node[detail,fill=white] at (4.96,.1) {same next ticket};
\end{tikzpicture}
\caption{One ticket in the symmetric difference distinguishes any two unequal used sets. The rejecting state cannot return to a valid state.}\label{fig:8}
\end{figure}

Every subset is reachable, for instance by presenting its elements in increasing order. If \(S\ne T\), interchange their names if necessary and take \(j\in S\setminus T\). The one-ticket continuation \(j\) distinguishes the prefixes. Invalid prefixes form one more class. The empty continuation distinguishes this class from every valid one.

Conversely, a reader can store \(S\), inserting a valid new ticket and entering a permanent rejection state on any error. This proves that the exact number of states, including the case \(n=0\), is \(2^n+1\). We now specify the supply that gives \(A_8\).

\clearpage
\opening{Determining the ticket supply}{supply}
An address is a word in prefix notation. A labeled leaf is an address. A joining symbol followed by two addresses is another. These words encode the trees of Section~\ref{n:7} with the remaining tree first and the detached child second. A cell has four addresses, one on each of four axes.

\head{The network}
A common input provides two addresses, two natural numbers and four typed records. There are 109 ways to read it. Seven read the addresses, the two numbers \(u,v\) and \(u+1,u+v,uv\). Fourteen return constants. There are 17 readings at each of four levels for values, types, functions, pairs and lists, and two lifts for each of ten level pairs. The list is \Term{Tickets.cards}. Twice in succession, retain the list and add the join of each ordered pair of its current readings.

Choose two readings and two axes, allowing repetitions. The initial lamp lights at a cell if some common input gives both indicated addresses. In each layer retain the lamps and add two kinds of tests. For every sublist, light a new lamp where all members are dark. For every lamp and axis, light a new lamp where the old lamp is dark on the entire line obtained by varying that coordinate. Use \(4^{109^2}\) layers.

At time \(t\), read every lamp at the cell with the numeral \(t\) on all four axes. Record the time of its first flash, using zero for a lamp that never lights. Let \(n\) be the largest recorded time. Each layer is finite and a nonempty set of flash times has a least element. Thus \(n\) is finite and \(A_8=2^n+1\).

\head{A late first flash}
Three axes carry a file-energy setting. A joint match gives initial energy zero. Failing this, either individual match gives one and no match gives two. Repeating a reading on the same axis detects the individual match. In two layers, negate the selected readings and test joint darkness to isolate a pattern. A line test then detects whether any change of one coordinate realizes the pattern. Hence minimizing an energy on one site costs three layers of agreement. Sums and truncated differences preserve agreement directly. By induction the readings after \(3t\) layers determine all energies at round \(t\). Four more layers suffice for any union of final patterns.

Choose a largest file name \(j\) and a finite catalogue \(E\) containing it. Sequential merging of at most \(j+1\) files shows \(A_7\le m=(j+1)^2\). Put
\[
\begin{aligned}
 Z(W)(P)(R)(T)(p)(x)&=(\rep W{p(x)}P)(R)(T)(p)(x),\\
 T_8&=Z(Z(\mathcal R))(C)(C(S))(T_4),\\
 L_8(x)&=q(T_8(L_7)(x)+2).
\end{aligned}
\]
Retain time on one axis and put three copies of the file on the others. Within \(3\cdot2^{7228}+4+9+4+1\le4^{109^2}\) layers we test whether \(t>L_8((i+1)^2)\) for every \(i\in E\), using the round-3,100 threshold test and the energy defining \(E\). Finiteness of \(E\) ensures a flash. It cannot occur by time \(L_8(m)\), so \(A_8>n>L_8(m)>F(A_7)\).

\topic{9}{The greatest number of full committees}
A roster carries a symmetric relation of rivalry. A committee is \emph{full} if no two distinct members are rivals and every outsider has a rival on the committee. A full committee need not have the largest possible size. We count how many different full committees a single roster can have.

Include every diagonal pair in the relation \(r\), so that the second line below also covers the members themselves. Here \(v\) is the roster and \(s\) is the membership test.
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{full}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{r}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Conflict}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{v}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Roster}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{s}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Committee}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{o}{(}\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{x}\PYG{+w}{ }\PYG{n+nb+bp}{∈}\PYG{+w}{ }\PYG{n}{v}\PYG{o}{,}\PYG{+w}{ }\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{y}\PYG{+w}{ }\PYG{n+nb+bp}{∈}\PYG{+w}{ }\PYG{n}{v}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{s}\PYG{+w}{ }\PYG{n}{x}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{s}\PYG{+w}{ }\PYG{n}{y}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n}{x}\PYG{+w}{ }\PYG{n}{y}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{x}\PYG{+w}{ }\PYG{n+nb+bp}{=}\PYG{+w}{ }\PYG{n}{y}\PYG{o}{)}\PYG{+w}{ }\PYG{n+nb+bp}{∧}
\PYG{+w}{  }\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{x}\PYG{+w}{ }\PYG{n+nb+bp}{∈}\PYG{+w}{ }\PYG{n}{v}\PYG{o}{,}\PYG{+w}{ }\PYG{n+nb+bp}{∃}\PYG{+w}{ }\PYG{n}{y}\PYG{+w}{ }\PYG{n+nb+bp}{∈}\PYG{+w}{ }\PYG{n}{v}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n}{x}\PYG{+w}{ }\PYG{n}{y}\PYG{+w}{ }\PYG{n+nb+bp}{∧}\PYG{+w}{ }\PYG{n}{s}\PYG{+w}{ }\PYG{n}{y}
\end{Verbatim}

\head{The extremal graph}
Let \(b(n)\) be the greatest count on \(n\) names. Only the graph on the names matters, so the maximum exists. We show that \(b(3m)=3^m\). For the lower bound take \(m\) disjoint triangles. Each committee must take exactly one name from every triangle.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot,x=1cm,y=1cm]
\foreach \x/\sel/\ell in {0/1/1,3/2/2,8/3/m}{
\begin{scope}[xshift=\x cm]
\coordinate (v1) at (0,1.56);
\coordinate (v2) at (-.89,0);
\coordinate (v3) at (.89,0);
\draw[wire] (v1)--(v2)--(v3)--cycle;
\foreach \k in {1,2,3}{\draw[draw=sea,fill=white] (v\k) circle (.132);}
\draw[draw=bronze,fill=bronze] (v\sel) circle (.135);
\node[detail] at (0,-.54) {group \(\ell\)};
\end{scope}}
\node at (5.45,.68) {\(\cdots\)};
\end{tikzpicture}
\caption{Edges join rivals. The three choices in any one group are independent of the choices in every other group. The filled vertices indicate a full committee.}\label{fig:9}
\end{figure}

For the upper bound we follow Wood~\cite{wood}. In a maximizing graph choose a vertex of minimum degree. Its closed neighborhood has size \(t\), say. Every full committee meets this neighborhood. After choosing a member there, delete its closed neighborhood. This removes at least \(t\) vertices. The remaining committee is full on the remaining graph, since none of the remaining vertices was covered by the chosen member.

There is just one full committee on the empty roster. Induction now gives \(b(n)\le t\,3^{(n-t)/3}\le3^{n/3}\), using \(t^3\le3^t\) for positive integers \(t\). The bound holds even if some committees were counted more than once.

\clearpage
\opening{An electorate determined by ballots}{ballots}
Among final ballots passed by only finitely many voters, take \(m\) to be the largest size of the entire passing electorate. Each voter has five dossiers. A dossier is a finite ordered binary tree with labeled leaves, stored by the paths to its leaves. For voter \(i\), each dossier is the single leaf marked \(i\).

\head{Initial ballots}
A form supplies two dossiers, two balances and a page of typed data at each of four levels. A page contains two typed values, a function on the first type, its target type, a list and two type keys. The list \Term{Caucus.fields} has
\[
              12+17+4\cdot31+10\cdot21=363
\]
positions. These read account data, fixed values, individual pages and lifts between levels. Five times, take the original fields and all ordered pairs from the preceding list, joining each pair under a new root. A ballot requests any collection of matches of dossiers to these readings. One form must satisfy all the requests together.

\head{Later ballots}
Give each name on a finite roster an earlier ballot. Choose a rivalry graph and leave any subset of the dossiers open to change. The new ballot passes if, for every completion of those dossiers, the yes votes form a full committee. Use \(2^{\binom{363}{2}}\) rounds.

There are finitely many initial tests. At a later round, even an arbitrarily long roster acts through a Boolean function of the preceding finite list of answers, followed by one of 32 choices of open dossiers. Thus each round has finitely many different ballots. At least one has no voters, by requiring one dossier to match both zero and one and repeating the test on a one-name roster. The largest finite electorate \(m\) exists. Set \(A_9=b(3m)=3^m\).

\head{Bounding the electorate from below}
Make one candidate always vote yes and conflict with every other candidate. Fullness requires all the other votes to be no. This implements joint negation, also with dossiers left open. Two rounds per layer suffice to reproduce the lamps of Section~\ref{n:8} on four dossiers, leaving the fifth for \(i\). Set
\[
\begin{aligned}
 Y_0&=\mathcal R,\quad Y_{t+1}=Z(Y_t),\\
 T_9(p)(x)&=Y_{p(x)}(C)(C(S))(T_4)(p)(x),\\
 L_9(x)&=q(T_9(L_8)(x)+2).
\end{aligned}
\]
Choose a lamp whose first flash occurs at the last starting time \(n\). Fix \(i\) and vary the four other dossiers. Require \(i\le L_9(2^j+1)\) if they all hold the same numeral \(j\) and the lamp flashes at \(j\). Three rounds for implication and one for universal completion bring the cost to \(2\cdot4^{109^2}+4\le2^{\binom{363}{2}}\). The flash at \(n\) bounds the electorate. Every flash has \(2^j+1\ge 2^n+1=A_8\), so every voter through \(q(A_8+2)\) passes. Consequently \(A_9\ge m>F(A_8)\).

\topic{10}{The fewest rectangles that draw a table}
Index both axes of a square table by the same collection of binary strings. Initially every cell is black. A move selects any rows and any columns and reverses the color at every intersection. The target is white exactly where the two strings have disjoint supports. How many moves does it take to draw the target?

\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{apart}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{x}\PYG{+w}{ }\PYG{n}{y}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Row}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:=}\PYG{+w}{ }\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{i}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{x}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n+nb+bp}{=}\PYG{+w}{ }\PYG{n}{true}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{y}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n+nb+bp}{=}\PYG{+w}{ }\PYG{n}{false}

\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{paint}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{x}\PYG{+w}{ }\PYG{n}{y}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Row}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{List}\PYG{+w}{ }\PYG{n}{Tile}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{Bool}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{o}{[]}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{false}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n}{a}\PYG{n+nb+bp}{::}\PYG{n}{l}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{a}\PYG{n+nb+bp}{.}\PYG{l+m}{1}\PYG{+w}{ }\PYG{n}{x}\PYG{+w}{ }\PYG{n+nb+bp}{\PYGZam{}\PYGZam{}}\PYG{+w}{ }\PYG{n}{a}\PYG{n+nb+bp}{.}\PYG{l+m}{2}\PYG{+w}{ }\PYG{n}{y}\PYG{o}{)}\PYG{+w}{ }\PYG{n+nb+bp}{\PYGZca{}\PYGZca{}}\PYG{+w}{ }\PYG{n}{paint}\PYG{+w}{ }\PYG{n}{x}\PYG{+w}{ }\PYG{n}{y}\PYG{+w}{ }\PYG{n}{l}
\end{Verbatim}
A tile consists of two tests, one for the row and one for the column. The operator \Term{\textasciicircum\textasciicircum} adds their joint contribution to the remaining moves modulo two.

\head{The cost for all strings of width \(w\)}
Identify each string with its set \(S\) of ones. Order these sets by increasing cardinality, resolving ties arbitrarily. Put the column for the complement of \(T\) in \(\{0,\ldots,w-1\}\) opposite the row for \(T\). In this order the table has entry
\[
      D_{S,T}=\mathbf 1\{S\cap T^{\mathrm c}=\varnothing\}
              =\mathbf 1\{S\subseteq T\}.
\]
Thus it is upper triangular with diagonal ones. It has full rank \(2^w\) over the field with two elements.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot,x=1cm,y=1cm]
\draw[draw=sea,fill=pale] (0,2.63)--(3.45,2.63)--(3.45,0)--cycle;
\draw[draw=deep] (0,0) rectangle (3.45,2.63);
\foreach \k in {.11,.36,.63,.89}{\node[fill=white,inner sep=1.4pt] at ({3.45*\k},{2.63*(1-\k)}) {\(1\)};}
\node at (.8,.62) {\(0\)};
\node at (2.49,2) {\(*\)};
\node[detail] at (1.73,-.39) {disjointness table};
\draw[flow] (6.04,1.33)--(4.01,1.33) node[midway,above] {\(\sum\bmod 2\)};
\draw[deep] (6.54,0) rectangle (9.99,2.63);
\foreach \x in {7.04,8.59,9.13}{\foreach \y in {.32,1.16,1.62}{\draw[draw=bronze,fill=sand] (\x,\y) rectangle ++(.38,.35);}}
\node[detail] at (8.27,-.39) {one term \(u v^{\mathsf T}\)};
\end{tikzpicture}
\caption{Complementing the column labels exposes a triangular matrix. A single move has rank at most one, even if its rows and columns are scattered. The asterisk permits either value.}\label{fig:10}
\end{figure}

A move is the outer product of its two indicator vectors. Subadditivity of rank therefore requires at least \(2^w\) moves~\cite{rank}. One move per row, using just the white cells in that row, suffices. The remaining question is the width \(w\) forced by the tests.

\clearpage
\opening{How the tests generate every row}{width}
A key names a constant or joins two keys. A constant pairs a natural tag with a typed value at level four. Formally a key acts on every level-five binary algebra with prescribed constants and commutes with homomorphisms. Evaluating it in the free algebra yields a term. Evaluation of that term in any other algebra recovers the action by the homomorphism property.

\head{The inputs}
There are 17 ports for keys and one shared sample. The sample supplies two keys, two counts and a pair of channels at each of four levels. Each channel contains a typed function, an argument, an argument history and an auxiliary type. The list \Term{Parity.instruments} has \(34+4\cdot50+10\cdot32\) positions for basic readings, channel observations and lifts.

Initially test equality of two keys, whether a third key joins two others, or whether a key matches a sample reading. Include the constant one and close under sums and products modulo two. In one round, project a test by asking whether it succeeds for some choice of the inputs on any given subset of ports, optionally varying the sample too. Close under polynomials again. Take \(2^{2^{17}}\) rounds.

\head{The width}
A test gives bit \(i\) by asking whether some sample passes with the numeral \(i\) at every port. A finite list of tests admits only finitely many Boolean functions and there are finitely many projections. Hence there are finitely many distinct strings. Keep only the strings of finite support. Let \(w\) be the smallest common bound such that every bit at \(i\ge w\) is zero.

Include the zero string and close under addition modulo two and the shift \(u(i)\mapsto u(i+1)\). If \(w>0\), a retained string has a one at \(w-1\). Its first \(w\) shifts, starting at shift zero, have distinct last nonzero positions. They form a triangular basis. We obtain all \(2^w\) strings, also when \(w=0\), and therefore \(A_{10}=2^w\).

\head{A high bit}
Define
\[
\begin{aligned}
 O(f)(w)(v)(u)(T)(p)(x)&=(\rep f{p(x)}w)(v)(u)(T)(p)(x),\\
 T_{10}&=O(O(Z))(\mathcal R)(C)(C(S))(T_4),\\
 L_{10}(x)&=q(T_{10}(L_9)(x)+2).
\end{aligned}
\]
Every form has a representing sample. Each field is a probe. Five projections implement the joins, using two temporary ports per join, and a sixth chooses the common form. Each ballot round takes one projection since \(\forall=\neg\exists\neg\). Fix \(i\) at port zero. Project the sample and five ports carrying one numeral \(j\), using a ballot with \(m\) voters. This costs \(6+2^{\binom{363}{2}}+1\le2^{2^{17}}\) rounds. The resulting string tests whether some passing voter \(j\) satisfies \(i\le L_{10}(3^{j+1})\). It has finite support. Among \(m\) distinct voters some \(j+1\ge m\), so \(3^{j+1}\ge A_9\). Thus \(A_{10}\ge w>L_{10}(3^{j+1})>F(A_9)\).

\topic{11}{The most wires in a network without triangles}
There are infinitely many addresses but only finitely many eligible ones. Eligibility will depend on how many other addresses are indistinguishable under a specified family of tests. Among the eligible addresses we may run a wire between any two distinct addresses, subject to one prohibition. No three may be connected in pairs.

\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{legal}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{r}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Net}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{o}{(}\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{i}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n+nb+bp}{=}\PYG{+w}{ }\PYG{n}{false}\PYG{o}{)}\PYG{+w}{ }\PYG{n+nb+bp}{∧}\PYG{+w}{ }\PYG{o}{(}\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n}{j}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n}{j}\PYG{+w}{ }\PYG{n+nb+bp}{=}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n}{j}\PYG{+w}{ }\PYG{n}{i}\PYG{o}{)}\PYG{+w}{ }\PYG{n+nb+bp}{∧}
\PYG{+w}{  }\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n}{j}\PYG{+w}{ }\PYG{n}{k}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n}{j}\PYG{+w}{ }\PYG{n+nb+bp}{=}\PYG{+w}{ }\PYG{n}{true}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n}{k}\PYG{+w}{ }\PYG{n+nb+bp}{=}\PYG{+w}{ }\PYG{n}{true}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n}{j}\PYG{+w}{ }\PYG{n}{k}\PYG{+w}{ }\PYG{n+nb+bp}{=}\PYG{+w}{ }\PYG{n}{false}
\end{Verbatim}
The function \(r\) records the presence of a wire. An undirected wire contributes one to the degree of each of its endpoints.

\head{The exact maximum}
Suppose that \(n\) addresses are eligible. For \(n>0\), choose an optimal network on all \(n\) addresses and a vertex of largest degree \(d\). No two of its neighbors can be connected. Every wire must therefore meet the remaining set of \(n-d\) vertices. Each of these vertices is incident to at most \(d\) wires. Even if we count some wires twice, we obtain
\[
             A_{11}\le d(n-d)
                  =\tfrac14 n^2-(d-\tfrac12 n)^2.
\]

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot]
\draw[draw=sea,fill=pale,rounded corners=3pt] (0,0) rectangle (3.92,2.5);
\draw[draw=bronze,fill=sand,rounded corners=3pt] (6.35,0) rectangle (10.27,2.5);
\foreach \y in {.36,1.25,2.14}{
  \foreach \z in {.36,1.25,2.14}{\draw[wire,line width=.52pt] (3.35,\y)--(6.93,\z);}
}
\foreach \y in {.36,1.25,2.14}{
 \draw[draw=sea,fill=white] (3.35,\y) circle (.1);
 \draw[draw=bronze,fill=white] (6.93,\y) circle (.1);}
\node[detail] at (1.56,1.25){neighbors\\of the chosen\\vertex};
\node[detail] at (8.65,1.25){remaining\\vertices};
\node at (1.96,-.42) {\(d\)};
\node at (8.31,-.42) {\(n-d\)};
\end{tikzpicture}
\caption{All wires meet the set on the right. In the extremal construction every wire crosses the partition and the two parts differ in size by at most one.}\label{fig:11}
\end{figure}

Take parts of sizes \(\lfloor n/2\rfloor\) and \(\lceil n/2\rceil\) and use all cross pairs. Two of any three vertices lie in the same part, so this network has no triangle. This proves Mantel's formula~\cite{mantel}
\[
                A_{11}=\lfloor n^2/4\rfloor ,
\]
also valid for the empty set. The formal definition permits us to omit eligible addresses, which cannot help since any missing ones can be added as isolated vertices.

\clearpage
\opening{Which addresses are eligible?}{addresses}
A letter consists of a natural number, a typed value and a finite list of enclosed letters. Attaching \(x\) to \(y\) prepends \(x\) to that list in \(y\). There are 20 letter slots and a tray of two drawers. Each drawer holds a letter, a count and four parcels of typed data. A parcel contains a current value and its history, a function with the appropriate input type and an auxiliary type.

At address \(i\), place the letter for the numeral \(i\) in every slot. Initialize both drawers with the zero letter, count zero and identity functions with zero input and empty history.

\head{Counting replacements}
A state has an initial color given by the answers to three kinds of questions. Are two letters equal? Does attaching one letter to another give a specified letter? Does a slot agree with a reading from the tray? The possible readings are listed in \Term{Exchanges.lenses}.

For each slot, and also for the whole tray, consider replacing its contents while holding everything else fixed. The unchanged state is included. For each old color, record whether zero, one, or at least two distinct states of that color are attainable. Append all these records to the old color. Repeat \(2^{2^{18}}\) times.

At every round, the number of colors is finite. For each old color and each of 21 choices of what to replace there are only three outcomes. Keep precisely the starting addresses whose final color occurs at finitely many starting addresses. A finite union of finite classes is finite, as required.

\head{Transferring the high bit}
A projection in Section~\ref{n:10} varies up to 17 keys and a sample. Letters represent keys. The tray realizes every sample probe. Retain \(i\) in slot zero, put a common numeral \(j\) in slots 1 through 17 and choose a witness tray. Matching replacements preserve equality between these slots, although the common numeral may change. Thus one block of 18 replacements per round, plus the initial choices, suffices. This costs \(18\cdot2^{2^{17}}+18\le2^{2^{18}}\) refinements. The extra distinction between one and two will matter in the next comparison.

Let \(V_0=Z,\ V_{k+1}=O(V_k)\) and set
\[
\begin{aligned}
 T_{11}(p)(x)&=V_{p(x)}(\mathcal R)(C)(C(S))(T_4)(p)(x),\\
 L_{11}(x)&=q(T_{11}(L_{10})(x)+2).
\end{aligned}
\]
Choose a retained string with last one at \(w-1\), where \(A_{10}=2^w\). The final color determines whether \(i\le L_{11}(2^{j+1})\) for some one-bit position \(j\) of this string. Only finitely many addresses pass, since the support is finite. All addresses through \(L_{11}(2^w)\) pass and are therefore eligible. Thus \(n\ge L_{11}(A_{10})+1\). For \(n\ge4\), Mantel's formula gives \(A_{11}\ge n>F(A_{10})\).

\topic{12}{The longest sequence with prescribed subsequences}
At each term of a sequence of distinct natural numbers, record the length of the longest increasing subsequence ending there and the corresponding length for decreasing subsequences. Count steps, so that a single term has length zero. Either subsequence can skip as many terms as necessary.

A diagram \(B\) is a finite subset of \(\N^2\) closed under decreasing either coordinate. We allow a sequence precisely when its pairs of lengths belong to \(B\). Downward closure makes this equivalent to checking \emph{all} pairs of lengths attainable at each position.
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{play}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{B}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Board}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{f}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Score}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{n}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{o}{(}\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n}{j}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n+nb+bp}{\PYGZlt{}}\PYG{+w}{ }\PYG{n}{j}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{j}\PYG{+w}{ }\PYG{n+nb+bp}{\PYGZlt{}}\PYG{+w}{ }\PYG{n}{n}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{f}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n+nb+bp}{≠}\PYG{+w}{ }\PYG{n}{f}\PYG{+w}{ }\PYG{n}{j}\PYG{o}{)}\PYG{+w}{ }\PYG{n+nb+bp}{∧}
\PYG{+w}{  }\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{i}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n+nb+bp}{\PYGZlt{}}\PYG{+w}{ }\PYG{n}{n}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n+nb+bp}{∀}\PYG{+w}{ }\PYG{n}{a}\PYG{+w}{ }\PYG{n}{b}\PYG{o}{,}\PYG{+w}{ }\PYG{n}{rising}\PYG{+w}{ }\PYG{n}{f}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n}{a}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{falling}\PYG{+w}{ }\PYG{n}{f}\PYG{+w}{ }\PYG{n}{i}\PYG{+w}{ }\PYG{n}{b}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{B}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{a}\PYG{o}{,}\PYG{n}{b}\PYG{o}{)}
\end{Verbatim}

\head{The optimum for one diagram}
The longest sequence has exactly \(|B|\) terms. The labels form an Erd\H{o}s--Szekeres tableau~\cite{tableaux}. Given two positions in order, the later term either exceeds the earlier one or is smaller. In the first case it extends an increasing subsequence ending at the earlier position. In the second case it extends a decreasing one~\cite{seidenberg}. In either case the two labels differ. This gives the upper bound.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot]
\foreach \row/\len in {0/6,1/5,2/5,3/3,4/1}{
\foreach \col in {1,...,\len}{
\draw[draw=sea,fill=pale] ({.57*\col},{-.57*\row}) rectangle ++(.57,-.57);}
\draw[trace] (.71,{-.57*\row-.285}) -- ({.57*\len+.45},{-.57*\row-.285});}
\draw[flow] (0,.05)--(0,-2.85);
\node[detail] at (0,.41){\(a\)};
\node[detail] at (4.25,.35){\(b\)};
\draw[flow] (.57,.35)--(3.91,.35);
\node[detail,anchor=west] at (4.65,-.24) {Scores decrease along a row.};
\node[detail,anchor=west] at (4.65,-1.23) {Each new row uses scores above\\all those of the preceding rows.};
\node[detail,anchor=west] at (4.65,-2.42) {Read from top to bottom.};
\end{tikzpicture}
\caption{The two coordinates give the row and column, starting at zero. A rising subsequence can use at most one term in each row. A falling subsequence stays in a single row.}\label{fig:12}
\end{figure}

Choose \(t\) strictly bounding both coordinates. Read the rows in order and assign the score \(ta+t-1-b\) to cell \((a,b)\). The term in cell \((a,b)\) has at most \(a\) rising steps and \(b\) falling steps. The bounds are attained by using one term from each earlier row and, separately, all earlier terms from the current row. The construction uses every cell.

\clearpage
\opening{Diagrams cut out by pairs of images}{masks}
Each image has 25 tiles in a square and a palette. A tile is a typed pixel with a tone, or an ordered overlay of two tiles. A palette contains two reference tiles, two brightness readings and pairs of filters at four type levels. A filter supplies a function, a current input, an input history and a background type.

\head{Masks}
A mask tests an ordered pair of images. The elementary masks test palette equality, equality of specified tiles across the images, equality of a tile to an overlay of two others and agreement of a tile with a palette reading. A calibration mask asks if the second image is solid at the first brightness reading of the first image. In \Term{Galleries.backgrounds}, the first tile comes from the first image, the others and the swatch from the second. Indices may repeat. Solid \(a\) has the default palette and a tone-zero pixel carrying \(a\) at every position.

Include the constant true mask and close under intersection, complement and reversal of the two inputs. In each layer retain these masks, add every relational product
\[
              (P Q)(x,y)\ \iff\ \exists z,\ P(x,z)\land Q(z,y),
\]
and take the same closure. Use \((2^{25})!\) layers. Each closure uses Boolean functions on a finite list of tests and their reversals. Each layer therefore has only finitely many distinct masks, despite the infinite range of \(z\).

Apply a final mask to solid images of shades \(a,b\) to select cells \((a,b)\). Keep the resulting diagrams that are finite and downward closed. They include the empty diagram. Let \(A_{12}\) be the greatest length attainable for any of them, equivalently the largest area.

\head{A large square}
Use 20 tiles for the slots in Section~\ref{n:11} and the palette for its tray. Fix the remaining five tiles to prevent false multiplicities. One product detects a replacement leading to a specified color. To detect two, keep the first destination and search within the same replacement class for a different destination of that color. This uses the symmetry and transitivity of agreement outside the replaced component. Including one initial layer and two final products, the cost is \(1+2\cdot2^{2^{18}}+2\le(2^{25})!\).

Define the next iteration by
\[
\begin{aligned}
 \mathcal U(f)(s)(w)(v)(u)(T)(p)(x)&=(\rep f{p(x)}s)(w)(v)(u)(T)(p)(x),\\
 T_{12}&=\mathcal U(\mathcal U(O))(Z)(\mathcal R)(C)(C(S))(T_4),\\
 L_{12}(x)&=q(T_{12}(L_{11})(x)+2).
\end{aligned}
\]
Let \(j\) be the largest eligible address. Reversing calibration and projecting recognizes solid images. Use an intermediate image with tile zero from solid \(i\) and every other tile from solid \(k\). Test \(i\le L_{12}((k+1)^2)\) for some solid \(k\) in the finite starting color class of \(j\). This gives a finite initial segment. Applying the test to each coordinate gives a square. Since \(A_{11}\le(j+1)^2\), its side exceeds \(F(A_{11})\), and so does \(A_{12}\).

\topic{13}{A tree that determines its own leaf rule}
A fork can have infinitely many children, yet its evaluation needs only a finite number of them. What determines this number? The value returned by the first child does. That child and its siblings can themselves be forks, with no common finite bound on their depths.

Let \(\bullet\) denote a leaf and \(\langle t_0,t_1,\ldots\rangle\) a fork in a well-founded tree. A leaf applies a function \(b:\N\to\N\) to its input. Write \(r_b(t,n)\) for the value of tree \(t\) on input \(n\). At a fork set \(g_i(x)=r_b(t_i,x)\), then evaluate
\[
        c=g_0(n),\qquad v_0=n,\qquad v_{i+1}=g_i(v_i)
             \quad(c>i),\qquad r_b(t,n)=2^{v_c+1}.
\]
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{batch}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{g}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{Scale}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{n}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{Nat}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{l+m+mi}{0}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{n}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n}{k}\PYG{n+nb+bp}{+}\PYG{l+m+mi}{1}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{g}\PYG{+w}{ }\PYG{n}{k}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{batch}\PYG{+w}{ }\PYG{n}{g}\PYG{+w}{ }\PYG{n}{n}\PYG{+w}{ }\PYG{n}{k}\PYG{o}{)}

\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{visit}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{g}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{Scale}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{n}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{l+m+mi}{2}\PYG{+w}{ }\PYG{n+nb+bp}{\PYGZca{}}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{batch}\PYG{+w}{ }\PYG{n}{g}\PYG{+w}{ }\PYG{n}{n}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{g}\PYG{+w}{ }\PYG{l+m+mi}{0}\PYG{+w}{ }\PYG{n}{n}\PYG{o}{)}\PYG{+w}{ }\PYG{n+nb+bp}{+}\PYG{+w}{ }\PYG{l+m+mi}{1}\PYG{o}{)}
\end{Verbatim}
The count is fixed before the loop starts. If \(c>0\), the first update evaluates child zero again on the same input, so \(v_1=c\).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot]
\node[card,minimum width=1.46cm] (x) at (.28,0) {input \(n\)};
\node[card,minimum width=1.47cm] (a) at (2.76,0) {\(g_0\)};
\node[card,minimum width=1.47cm] (b) at (5.12,0) {\(g_1\)};
\node (dots) at (6.75,0){\(\cdots\)};
\node[card,minimum width=1.66cm] (c) at (8.51,0) {\(g_{c-1}\)};
\node[gold,minimum width=2.7cm] (d) at (2.76,1.64){\(c=g_0(n)\)};
\node[gold,minimum width=2.7cm] (r) at (8.51,1.64){\(2^{v_c+1}\)};
\draw[flow] (x)--(a);\draw[flow] (a)--node[midway,above]{\(v_1\)}(b);
\draw[flow] (b)--(dots);\draw[flow] (dots)--(c);
\draw[trace] (x)|-(d);\draw[trace] (c)--(r);
\draw[trace,dashed] (d) --node[above,midway,detail]{sets the loop length} (r);
\draw[draw=sea,decorate,decoration={brace,mirror,amplitude=4pt}] (2,-.7)--(9.35,-.7) node[midway,below=7pt,detail]{first \(c\) children, in order};
\end{tikzpicture}
\caption{Evaluation of a fork. The top left call determines how many children to visit. If the count is zero, the lower path is empty and \(v_c=n\).}\label{fig:13}
\end{figure}

Induction on the tree shows that every child returns a natural number on every input. This gives a finite \(c\) and then a finite \(v_c\) by ordinary induction. Neither argument needs a bound on the depths of the siblings. Recursion of finite type on well-founded trees also occurs in the functional interpretation of inductive definitions~\cite{towsner}.

We next specify the initial rule \(b\), then the tree that replaces it with a new rule for the final evaluation.

\clearpage
\opening{From accessibility to the first leaf rule}{initialrule}
A site has a sequence of messages and a sequence of ports. Messages have the algebraic interpretation used for keys in Section~\ref{n:10}. A port holds a message, a counter and four typed sockets, each with a value, a function, a list and an auxiliary type. At width \(w\), use the first \(w\) channels and ports. Compare messages, compare ports, test for the resting port and test messages against binary combinations and sensor readings from a pair of ports. There are \(3w^2+2519w^3\) positions in \Term{Canopy.instruments}, with 2,518 sensors and one binary combination per triple.

\head{A graph for each pair of sites}
Write \(c(x,y)\) for the two lists of successful tests on \((x,y)\) and \((y,x)\). For \(\ell\) tests, take all \(2^{2\ell}\) pairs of selections, including unrealizable ones. For each selection \(S\) from the list of triples of these pairs, add a test on \((x,y)\). Keeping that pair fixed, permit the step
\[
       v\longrightarrow u
       \quad\Longleftrightarrow\quad(c(x,u),c(u,y),c(u,v))\in S.
\]
The test holds when \(x\) is accessible, meaning that the relation unfolds at \(x\) to a well-founded tree. Retain all earlier tests. Use \(2^{2^w}\) rounds. The list is finite at every round, even though the graph can have infinitely many vertices.

Order matters. Selections preserve positions. To list selections recursively, first take those omitting the head and then those including it, in the same tail order. Products vary the right coordinate first. Repeated positions are retained.

\head{From a reading to a tree}
Let \(s_i\) send \(i\) on every channel with all ports at rest. Each selection from the full list of final pairs of selections gives a tape. Its bit \(i\) says whether \(c(s_i,s_i)\) is selected. Permit the step \(i\to i+1\) precisely at a set bit.

For any such relation, replace an inaccessible start by a leaf. At an accessible \(x\), make a fork whose candidate successors are \(x+1,0,1,2,\ldots\), in that order. A forbidden step gives a leaf. For a permitted step, unfold the successor recursively. Accessibility justifies every recursive call. Testing accessibility itself uses classical logic.

\head{Successive widths}
Set \(b(0)=1\). For \(w=b(j)\), form the list of tapes at width \(w\), of length \(s\). Join the trees starting at zero in this order under a single fork, padding with the trees for all-zero tapes. Evaluate the fork at \(s+w\) with leaf rule \(n\mapsto2^{n+1}\). Its value is \(b(j+1)\). The starting input ensures that all \(s\) tapes are visited. In particular, a tape with a long finite run of initial ones forces a long succession of exponentiations on the return path.

\clearpage
\opening{An operation on trees at every finite type}{hierarchy}
Given a rule \(b\) and tree \(t\), allow a finite network to query \(u(n)=r_b(t,n)\). Its wires range over numbers, functions on numbers and, recursively, functions on the preceding type. Gates test equality, application, successor, addition, multiplication or a query. Networks may negate a conjunction, quantify existentially over a wire or test accessibility. The coding in \Term{Canopy.port} uses the pairing \((i,j)\mapsto(i+j)^2+i\).

Numerical wires 0, 1 and 2 receive a parameter \(p\), a start \(x\) and a proposed successor \(y\), respectively. Other wires are initially zero or constant zero at their type. Its answer specifies a step. Unused codes specify successor. Build \(R_b(t)\) with child zero equal to \(t\). The remaining children branch by network code, then parameter, then starting point. At each start use the unfolding on the preceding page.

\head{Raising the type}
Let \(E_0\) be the type of trees, \(E_{d+1}=E_d\to E_d\). Brackets denote a fork, extended pointwise to higher types. A vertical bar separates a new first child from the rest. To extract a tree \(h(y)\), apply \(y\) successively to identities of the required types, using \(\bullet\) as the final argument. On trees \(h\) is the identity. For \(f:E_d\to E_d\) define
\[
\begin{aligned}
 P_f(y,\bullet)&=f(y),\\
 P_f(y,\langle t_i\rangle)&=f\bigl(\langle y\mid P_f(y,t_0),P_f(y,t_1),\ldots\rangle\bigr),\\
 y_0&=f(y),\qquad y_{i+1}=P_f(y_i,h(y_i)),\\
 U_d(f)(y)&=\langle y_0,y_1,\ldots\rangle .
\end{aligned}
\]
The recursion in \(P_f\) descends the guide tree. The orbit \(y_i\) uses ordinary recursion on \(i\). For a tree operation \(u\), let \(\mathcal C(u)(t)\) be the fork
\[
  \langle u(t),\ U_0(u)(t),\ U_1(U_0)(u)(t),\
                     U_2(U_1)(U_0)(u)(t),\ldots\rangle.
\]
Each successive term applies one more operator on the left.

\head{Using a guide}
Set \(\mathcal L_\bullet(u)=\mathcal C(u)\). At a fork \(s=\langle s_i\rangle\), put \(v=\mathcal C(u)\) and define
\[
            \mathcal L_s(u)=\mathcal C(\langle v\mid \mathcal L_{s_0}(v),\mathcal L_{s_1}(v),\ldots\rangle).
\]
Here again, the guide decreases in every recursive call, even though the function passed to the recursive call can grow.

\clearpage
\opening{The final evaluation and its lower bound}{treebound}
For a tree \(t\), form \(g=\mathcal C(R_b)(t)\). Define \(X_b(t)=\mathcal L_g(R_b)(g)\). Iterating \(X_b\) from a leaf supplies a new guide. Put
\[
 S_b=\langle\bullet,X_b(\bullet),\rep{X_b}2(\bullet),\ldots\rangle,\qquad
 Q_b=\mathcal L_{S_b}(X_b)(S_b),\qquad D_b(n)=r_b(R_b(Q_b),n).
\]
The same formulas apply to any leaf rule. This lets a subtree supply the rule for a completely new evaluation.

Assign a function \(I_t\) to every subtree of \(Q_b\). Let \(I_\bullet=b\). At a fork with children \(t_i\), use the evaluation of Fig.~\ref{fig:13} with \(g_i=D_{I_{t_i}}\). The recursion defining \(I\) descends the original tree. The new trees used in \(D\) have already been defined for arbitrary rules. This defines the new rule \(r\), the starting input \(n_0\) and the answer.
\[
                  r=I_{Q_b},\qquad n_0=r(0),\qquad A_{13}=D_r(n_0).
\]

\head{Forcing a long initial run}
Use the tile algebra of Section~\ref{n:12} to interpret messages. Every image can be encoded and recovered. A choice of \(S\) independent of its third reading detects a relational product by negating accessibility. If a suitable intermediate site \(u\) exists, the step to \(u\) is permitted and can be repeated there indefinitely. Otherwise no step is possible. The width \(w=b(2)\ge32\) suffices for 25 tiles and the required rounds, since \((2^{25})!+2\le2^{2^{32}}\).

Let \(a=A_{12}\). Among the \(a\) distinct labels of an optimal sequence choose the greatest coordinate \(k\), interchanging coordinates if needed so that row \(k\) is occupied. Then \(a\le y=(k+1)^2\). Put \(W_0=O,\ W_{i+1}=\mathcal U(W_i)\), and
\[
\begin{aligned}
 T_{13}(p)(x)&=W_{p(x)}(Z)(\mathcal R)(C)(C(S))(T_4)(p)(x),\\
 L_{13}(x)&=q(T_{13}(L_{12})(x)+2).
\end{aligned}
\]
The tape that sets bit \(i\) when \(i\le L_{13}((j+1)^2)\) for some occupied row \(j\) has finite support and includes every position through \(L_{13}(y)\). It follows the first child at every permitted advance. Returning from each such child adds at least one exponentiation. With \(T(h)=\rep{(x\mapsto2^x)}{h}(1)\) this gives \(b(3)>T(L_{13}(y)+2)\).

Induction on the tree shows that \(I_t\) dominates \(b\). The first child at the root of \(Q_b\) returns at least three at zero. The second child therefore exceeds \(b(3)\), and the remaining updates increase the result. Hence
\[
                 A_{13}>r(0)>b(3)>L_{13}(y)>F(a).
\]

\topic{14}{The total response of a population of functions}
A particle takes a list of samples and returns one sample. A sample can be a space of possible values, a value in a space, a pair of samples or a blank. Two particles can react to produce another. The split into two parents is reminiscent of binary coagulation~\cite{aldous}. Here the parents survive and reversing their order can change the product.

Start with two particles that always return the functions \(u,v:\N\to\N\), respectively. At each pulse, keep every particle and add one product per reaction channel for each ordered pair, including self-pairs. Count repeated products separately. Only the old population contributes parents in a pulse.
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{pulse}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{d}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Medium}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{c}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{List}\PYG{+w}{ }\PYG{n}{Particle}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{List}\PYG{+w}{ }\PYG{n}{Particle}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{n}{c}\PYG{+w}{ }\PYG{n+nb+bp}{++}\PYG{+w}{ }\PYG{n}{c}\PYG{n+nb+bp}{.}\PYG{n}{flatMap}\PYG{+w}{ }\PYG{k}{fun}\PYG{+w}{ }\PYG{n}{f}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{c}\PYG{n+nb+bp}{.}\PYG{n}{flatMap}\PYG{+w}{ }\PYG{k}{fun}\PYG{+w}{ }\PYG{n}{g}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{d}\PYG{n+nb+bp}{.}\PYG{n}{map}\PYG{+w}{ }\PYG{k}{fun}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{r}\PYG{+w}{ }\PYG{n}{f}\PYG{+w}{ }\PYG{n}{g}
\end{Verbatim}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot]
\node[card,minimum width=2.05cm] (a) at (0,0) {\(c_t\) particles};
\node[card,minimum width=2.55cm] (b) at (3.62,0) {\(c_t^2\) pairs};
\node[card,minimum width=2.85cm] (c) at (8.35,0) {\(262c_t^2\) products};
\node[gold,minimum width=2.85cm] (d) at (8.35,-1.68) {\(c_{t+1}\) particles};
\draw[flow] (a)--(b);
\draw[flow] (b)--node[above,detail]{channels}(c);
\draw[flow] (c)--(d);
\draw[trace] (a) |- node[near end,above,detail]{retain all parents} (d);
\end{tikzpicture}
\caption{Population size follows \(c_0=2\) and \(c_{t+1}=c_t+262c_t^2\). The return depends on what the particles compute.}\label{fig:14}
\end{figure}

\head{The 262 channels}
The list \Term{Fusion.medium} is fixed for both experiments. Its operations include quantification over entire spaces. When a test has several witnesses, we use Lean's fixed classical choice function throughout.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{}r@{\extracolsep{\fill}}p{.91\linewidth}@{}}
\toprule
16 & Read samples, form and apply functions, test, quantify and select.\\
13 & Construct pairs, lists, restricted spaces and indexed families.\\
11 & Form alternatives and labeled shapes with finite or countable arity.\\
34 & Iterate, process lists, perform arithmetic and supply constants.\\
88 & Perform eleven operations at each of eight type levels.\\
28 & Package values or supply spaces at seven transitions between levels.\\
72 & Lift a value or a space for each of 36 pairs of levels \(i\le j\).\\
\bottomrule
\end{tabular*}
\end{center}
After \(n\) pulses give every particle the empty list. When its answer has the designated representation of a function \(f:\N\to\N\), count \(f(n)\). All other answers contribute zero. Let \(Y_n(u,v)\) be the sum of these responses.

\clearpage
\opening{Two experiments with the same channels}{population}
For each split of a group of size \(k+2\) into two nonempty ordered groups, use their response functions as the two parents. Index a group of size \(k+1\) by \(k\). The complete recurrence is
\[
\begin{aligned}
 P_0(n)&=n+1,\\
 P_{k+1}(n)&=\sum_{i=0}^{k}2^{\,n+1+Y_n(P_i,P_{k-i})},\\
 b&=2^{262^2},\qquad m=P_b(b),\qquad A_{14}=P_m(m).
\end{aligned}
\]
Both parent indices are strictly smaller than the subscript on the left. Each pulse produces finitely many particles. Induction on \(k\) therefore defines each \(P_k\) on every natural input. The value of the first experiment supplies both the index and the input of the second.

\head{Finding the preceding tree among the products}
Put \(a=A_{13}\). To bound the first sum it suffices to exhibit a single particle. A product becomes available one pulse after the later of its two parents. In particular, a construction with several independent branches pays for the longest branch.

The channels represent trees and networks by labeled shapes. The equations at a leaf and a fork specify evaluation uniquely by tree induction. Selection can therefore return the evaluation function. A family indexed by the natural numbers stores one space for each wire level. Application at the next level and accessibility on each level then recover the network tests. Combining these with the sensor readings, tree recursion and final traversal takes at most 3,200 pulses. Two more give a particle carrying the constant function \(n\mapsto a\), for either choice of initial functions.

The split \((b-1,0)\) in the first experiment consequently gives \(m>2^{b+a}\). In particular \(m>a\) and \(m>2^{128}+48\).

\head{Following a moving argument}
Suppose that for each parent pair, a particle available by pulse \(2^{128}\) returns the designated representation of \(f\) on every sample list. Use the split \((k,0)\) in \(P_{k+1}\). Within another 48 pulses a product returns \(t\mapsto\max_{0\le j\le P_k(t)}f(j)\). Hence
\[
               P_{k+1}(m)>2^{m+f(j)}\qquad(0\le j\le P_k(m)).
\]
The function \(K(x)=H_x(x,x)\) is available by recursion on the arrow count and then on the second operand. Since \(P_0(m)>a\), each of the first \(a\) steps can use the preceding iterate of \(K\) for \(j\). The later steps preserve the bound because the parent \(P_k\) itself survives. Monotonicity of the arrow operations yields
\[
                  A_{14}>\rep K a(a)\ge\rep J a(a)=F(a).
\]

\topic{15}{A complete halting history for a bounded class of jobs}
A job \(p\) consists of a binary tape machine and a finite input. Its cost \(c(p)\) is the number of states plus the number of input bits. A two-way infinite tape contains zeros outside the input. Start in state zero at the first input position, a blank cell if the input is empty. Each instruction halts or writes one bit, moves left or right and enters a designated state, possibly the same one. A machine without states halts on its first step.

Dovetail the jobs~\cite{dovetail}. In round \(r\ge1\) append every job of cost \(r-1\), advance each active job by one step and keep halted jobs in their original positions. For a given cost, sort by number of states, then lexicographically by table and input. Tables use state order with zero before one. Halt comes first, followed by moves ordered by destination, written bit and direction, with left before right.

\head{The transcript}
Let \(m_r\) be the number of jobs present, and let \(\epsilon_{r,i}\) be one if job \(i\) has halted by the end of round \(r\), zero otherwise. Number jobs from zero. Encode the entire history by
\[
       z_0=0,\qquad z_r=2^{m_r}z_{r-1}
                +\sum_{i=0}^{m_r-1}2^i\epsilon_{r,i}.
\]
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{trace}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{List}\PYG{+w}{ }\PYG{n}{Bool}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{l+m+mi}{0}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{o}{[]}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n}{r}\PYG{n+nb+bp}{+}\PYG{l+m+mi}{1}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{n}{flags}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{r}\PYG{n+nb+bp}{+}\PYG{l+m+mi}{1}\PYG{o}{)}\PYG{+w}{ }\PYG{n+nb+bp}{++}\PYG{+w}{ }\PYG{n}{trace}\PYG{+w}{ }\PYG{n}{r}

\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{pack}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{List}\PYG{+w}{ }\PYG{n}{Bool}\PYG{+w}{ }\PYG{n+nb+bp}{→}\PYG{+w}{ }\PYG{n}{Nat}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{o}{[]}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{l+m+mi}{0}
\PYG{+w}{  }\PYG{n+nb+bp}{|}\PYG{+w}{ }\PYG{n}{b}\PYG{+w}{ }\PYG{n+nb+bp}{::}\PYG{+w}{ }\PYG{n}{tail}\PYG{+w}{ }\PYG{n+nb+bp}{=\PYGZgt{}}\PYG{+w}{ }\PYG{l+m+mi}{2}\PYG{+w}{ }\PYG{n+nb+bp}{*}\PYG{+w}{ }\PYG{n}{pack}\PYG{+w}{ }\PYG{n}{tail}\PYG{+w}{ }\PYG{n+nb+bp}{+}\PYG{+w}{ }\PYG{n}{b}\PYG{n+nb+bp}{.}\PYG{n}{toNat}
\end{Verbatim}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot]
\foreach \y/\len/\t in {1.44/2.3/{r-1},.72/3.33/r,0/4.65/{r+1}}{
\node[detail,anchor=east] at (1.27,\y){\(\t\)};
\draw[draw=sea,fill=pale] (1.56,{\y-.28}) rectangle ({1.56+\len},{\y+.28});}
\draw[draw=bronze,fill=sand] (3.86,.44) rectangle (4.89,1);
\draw[draw=bronze,fill=sand] (4.89,-.28) rectangle (6.21,.28);
\draw[trace] (2.31,2.14) -- (2.31,-.58);
\node[detail,anchor=west] at (2.42,2.06) {fixed job position};
\node[detail,anchor=west] at (6.8,1.44){earlier jobs};
\node[detail,anchor=west] at (6.8,.72){append cost \(r-1\)};
\node[detail,anchor=west] at (6.8,0){append cost \(r\)};
\end{tikzpicture}
\caption{Each row extends the preceding roster. Its bits record the new status of every job. In the packed integer the newest row occupies the low bits.}\label{fig:15}
\end{figure}

For width \(W>0\), let \(\tau(p)\) be the first halting step of a terminating job. Stop at
\[
 R(W)=\max\bigl(\{W\}\cup\{c(p)+\tau(p): W>c(p),\ p\text{ halts}\}\bigr).
\]
Set \(A_{15}=z_{R(W)}\). Only finitely many jobs have cost below \(W\). The maximum exists, although its definition invokes the halting problem~\cite{rado,frontier}.

\clearpage
\opening{Reading the history and setting its width}{width15}
A job of cost \(c\) takes its first step in round \(c+1\). Thus, if \(W>c\), a zero in the final row means it runs forever. If its bit is one, find the first one at this position among rounds \(c+1\) through \(R(W)\), inclusive. Subtracting \(c\) from that round number gives the first halting step.

The integer itself determines the row boundaries. Round one consists of a single one. Thus the bit length of \(z_r\) is \(\sum_{j=1}^r m_j\), a strictly increasing function of \(r\). A job with \(s\) states has \(4s+1\) instruction choices for each of \(2s\) table entries. Consequently
\[
       m_r=\sum_{c=0}^{r-1}\sum_{s=0}^{c}
                 (4s+1)^{2s}2^{c-s}.
\]
These counts and the lexicographic order determine each job's bit positions without replaying its execution.

\head{The allocation language}
A separate stack language fixes \(W\). Its nine initial type positions contain natural numbers, Booleans, propositions, integers, the unit and empty types, a universe, typed data and messages. Expanding a list retains every position and adds lists and all ordered function types. The new length is \(2q+q^2\), so the length plus one squares at every expansion. After 32 expansions, \(q=10^{2^{32}}-1\).

The alphabet \(\Sigma\) of \Term{Dovetail.Code.alphabet} has \(339+16q+5q^2\) positions. It includes arithmetic, abstraction, application, tests of propositions and witness selection. Execute a word \(s\) of length \(d=2^{32}\) on an empty stack. The request \(v(s)\) is the natural number tagged \Term{Cell.low} returned by its top item in the empty environment, or zero in the absence of such a value. Count positions with multiplicity. Set
\[
                     W=1+\sum_{s\in\Sigma^d}v(s).
\]
The alphabet and word length are finite. Only the allocation language can make the classical selections. The simulated machines have ordinary binary instructions.

\head{One request suffices}
Put \(a=A_{14}\). The type and reaction operations of Section~\ref{n:14} translate into a word of at most 6,717 instructions. Iteration of the arrow operation gives the function \(F\) in at most 72 instructions. With one application, at most 6,790 instructions request exactly \(F(a)\). Padding the word with identity instructions preserves the request. Hence \(W>F(a)\).

Even the zero-state machine admits all \(2^{F(a)}\) inputs of length \(F(a)\). Their bits in the last row follow the initial leading one in the transcript. Therefore
\[
                         A_{15}\ge 2^{2^{F(a)}}>F(a).
\]

\topic{16}{The smallest uniform sample for a set of random walks}
How many equally likely outcomes does it take to reproduce all the returns to zero of independent random walks? In this construction the answer to one such problem determines the lengths of the walks in a second.

A wire is a function of a finite list of local inputs. Its result is a value together with its type, or an absent signal. The value may itself be a type or a function. Layer zero contains one wire for the most recent local input and 3,880 positions for constants. The latter comprise 59 fixed positions, \(13+14\cdot34\) positions for operations at one type level and \(14^2\cdot17\) positions for operations at pairs of levels. The table of constants is part of the definition in \Term{ReturnLaw.Clock.palette}.

Retain each existing wire and extend the layer by applying each gate to each ordered quadruple of existing wires, allowing repetition. One gate removes the newest local input before evaluating its first wire. For each ordered pair of sorts from \Term{Sort 0} (propositions) through \Term{Sort 15}, there are three further gates. They form a dependent function type, abstract a function with a specified body, or apply a function to an argument. A failed typing condition produces an absent signal. Even choices differing only in an unused input occupy distinct positions. Thus the number of wires is determined by
\begin{equation}\label{eq:wires}
 w_0=3881,\qquad w_{h+1}=w_h+769w_h^4 .
\end{equation}

Evaluate every wire at depth \(h\) on the empty environment. A natural number becomes its output and every other result contributes zero. Denote the resulting list by \(\mathbf n(h)\). For a list \(\mathbf n=(n_k)_{k=1}^{\ell}\), let \(X^{(k)}\) be independent simple symmetric random walks on \(\mathbb Z\), starting at zero. Equal entries specify distinct independent walks. The joint return history is
\[
 \mathcal H_{\mathbf n}
 =\left(\bigl(\mathbf 1\{X^{(k)}_{2r}=0\}\bigr)_{r=1}^{n_k}\right)_{k=1}^{\ell}.
\]
Let \(P(h)\) be the smallest cardinality of a uniform finite probability space supporting a random variable with the law of \(\mathcal H_{\mathbf n(h)}\). Such a space exists by taking all complete paths. The last integer is
\begin{equation}\label{eq:last}
 h_1=P(2^{64}),\qquad A_{16}=P(h_1).
\end{equation}
\begin{Verbatim}[fontsize=\small,baselinestretch=1.04,breaklines=false,frame=leftline,framesep=4pt,rulecolor=\color{sea},xleftmargin=6pt,commandchars=\\\{\}]
\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{survey}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{height}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{o}{)}\PYG{+w}{ }\PYG{o}{:}\PYG{+w}{ }\PYG{n}{Nat}\PYG{+w}{ }\PYG{o}{:=}
\PYG{+w}{  }\PYG{n}{price}\PYG{+w}{ }\PYG{o}{(}\PYG{n}{Clock}\PYG{n+nb+bp}{.}\PYG{n}{lengths}\PYG{+w}{ }\PYG{n}{Clock}\PYG{n+nb+bp}{.}\PYG{n}{palette}\PYG{+w}{ }\PYG{n}{height}\PYG{o}{)}

\PYG{k+kn}{def}\PYG{+w}{ }\PYG{n}{first}\PYG{+w}{ }\PYG{o}{:=}\PYG{+w}{ }\PYG{n}{survey}\PYG{+w}{ }\PYG{o}{(}\PYG{l+m+mi}{2}\PYG{n+nb+bp}{\PYGZca{}}\PYG{l+m+mi}{64}\PYG{o}{)}
\end{Verbatim}

\clearpage
\opening{Why the last observation matters}{outcomes}
A sampler for a history must reproduce the probability of every event that can be read from the history. Consider just one event, that all walks finish at zero. We can read it by examining the last entry for each walk with a positive length. A walk of length zero already satisfies the condition.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
  route/.style={draw=deep,->,line width=.78pt},
  head/.style={font=\small\bfseries\sffamily,text=deep,align=center},
  info/.style={font=\small,text=deep,align=center,inner sep=0pt},
  ann/.style={font=\footnotesize\sffamily,align=center,text=deep,inner sep=1pt}]
 \node[head] at (0,1.18) {Network outputs};
 \node[head] at (4.25,1.18) {Return histories};
 \node[head] at (8.50,1.18) {Uniform sample};
 \foreach \i in {-.42,0,.42}{
   \foreach \j in {-.28,.28}{
    \draw[sea!60,line width=.52pt] (-.86,\i+.21)--(0,\j+.21)--(.86,\i+.21);
   }}
 \foreach \i in {-.42,0,.42}{
   \fill[deep] (-.86,\i+.21) circle(2pt);
   \fill[sea] (.86,\i+.21) circle(2.1pt);}
 \foreach \j in {-.28,.28}{\fill[sea] (0,\j+.21) circle(2.1pt);}
 \draw[route] (1.28,.21)--(2.74,.21);
 \begin{scope}[shift={(4.25,.21)},x=.18cm,y=.216cm]
   \draw[deep!55,line width=.55pt] (-6.75,0)--(6.8,0);
   \node[font=\scriptsize,text=deep,inner sep=0pt] at (-6.73,-.9) {\(0\)};
   \draw[sea,line width=1pt,line join=round] (-6,0)--(-5,1)--(-4,2)--(-3,1)--(-2,0)--(-1,-1)--(0,0)--(1,1)--(2,2)--(3,1)--(4,0)--(5,-1)--(6,-2);
   \foreach \r in {-2,0,4}{\fill[bronze] (\r,0) circle(2.05pt);}
 \end{scope}
 \draw[route] (5.77,.21)--(7.20,.21);
 \begin{scope}[shift={(8.50,.21)}]
   \foreach \i in {-3,-2,2,3}{
    \foreach \j in {-1,0,1}{
     \draw[draw=sea!90,fill=sea!10,line width=.55pt] (.305*\i-.129,.327*\j-.129) rectangle ++(.258,.258);}}
   \foreach \j in {-1,0,1}{\foreach \i in {-1,0,1}{\fill[deep!85] (.128*\i,.327*\j) circle(.63pt);}}
 \end{scope}
 \node[info] at (0,-.96) {Read one integer \(n\) from\\each wire at depth \(h\).};
 \node[info] at (4.25,-.96) {For each \(n\), record returns\\to zero during \(2n\) steps.};
 \node[info] at (8.50,-.96) {Minimize the number of\\equally likely outcomes.};
 \draw[deep!25,line width=.55pt] (-1.93,-1.70)--(10.43,-1.70);
 \node[ann] at (-.26,-2.19) {Initial depth};
 \node[ann] at (3.63,-2.19) {First minimum};
 \node[ann,text=sea,font=\footnotesize\bfseries\sffamily] at (9.03,-2.19) {Number 16};
 \node[text=deep] (a) at (-.26,-2.79) {\(\displaystyle 2^{64}\)};
 \node[text=deep] (b) at (3.63,-2.79) {\(\displaystyle h_1=P(2^{64})\)};
 \node[text=sea,fill=sea!6,draw=sea!60,inner sep=5pt] (c) at (9.03,-2.79) {\(\displaystyle A_{16}=P(h_1)\)};
 \draw[route] (a.east)--node[ann,below=3pt]{First pass}(b.west);
 \draw[route] (b.east)--node[ann,below=3pt]{Use \(h_1\) as the\\next depth}(c.west);
\end{tikzpicture}
\caption{Two passes determine \(A_{16}\). Each wire specifies an independent walk. The dots on the path mark returns to zero. A uniform sampler must give every joint history its correct probability. Its minimum size \(P(h)\) in the first pass becomes the network depth in the second.}\label{fig:twoPasses}\label{fig:16}
\end{figure}

\head{A necessary divisibility condition}
Suppose an event has probability \(a/b\) in lowest terms. In a space of \(m\) equally likely points the number of points assigned to that event is \(ma/b\), an integer. Hence \(b\mid m\). Applying this argument to the event above gives a lower bound on the size of any representation of the full history.

\head{When the condition is sufficient}
Every exact history has its own probability. If the same denominator \(b\) clears all these probabilities, we can give each history of probability \(p\) exactly \(bp\) tickets. The tickets then form a uniform space of size \(b\). The difficult direction is divisibility for histories that prescribe both returns and failures to return.

For a single walk, requiring a return breaks a path into pieces on which the two directions must occur equally often. Forbidding a return is handled by subtraction. These two observations show that the denominator obtained from the last observation alone already suffices for all the observations together.

\clearpage
\opening{An exact denominator for all return histories}{denominator}

Write \(s_2(n)\) for the number of set bits in \(n\). For a finite list \(\mathbf n\) put
\[
 T=\sum_k 2n_k,\qquad E=\sum_k s_2(n_k),\qquad b=T-E.
\]
Let \(Z_{\mathbf n}\) indicate that all the walks end at zero. A zero-step walk has an empty history and terminates at zero.

\begin{theorem}\label{thm:sample}
The joint history \(\mathcal H_{\mathbf n}\) and the single indicator \(Z_{\mathbf n}\) admit uniform representations of exactly the same sizes, namely the positive multiples of \(2^b\). In particular,
\begin{equation}\label{eq:price}
 P(h)=2^{\sum_{n\in\mathbf n(h)}(2n-s_2(n))},
\end{equation}
where the sum includes all multiplicities.
\end{theorem}
\begin{proof}
Every representation of the joint history represents the terminal event. The probability of that event is
\[
 \Pr(Z_{\mathbf n}=1)=2^{-T}\prod_k\binom{2n_k}{n_k}.
\]
The binary case of Kummer's theorem~\cite{kummer} gives \(v_2\binom{2n}{n}=s_2(n)\). The formal proof uses
\[
 (n+1)\binom{2n+2}{n+1}=2(2n+1)\binom{2n}{n}.
\]
The valuation and the digit sum both start at zero and change by \(1-v_2(n+1)\). The reduced denominator is therefore \(2^{T-E}\). Any uniform space realizing this probability has cardinality divisible by \(2^{T-E}\).

For the reverse implication, prescribe returns at a subset of the even observation times of one walk. Split at the prescribed times, leaving a free suffix of length \(2r\) after segments of lengths \(2a_1,\ldots,2a_s\). Additional returns are initially allowed. The number of paths is
\[
 2^{2r}\prod_{\nu=1}^s\binom{2a_\nu}{a_\nu}.
\]
Its valuation is at least \(s_2(n)\) because binary addition satisfies
\[
 s_2(n)=s_2\Bigl(r+\sum_\nu a_\nu\Bigr)
 \le s_2(r)+\sum_\nu s_2(a_\nu)
 \le 2r+\sum_\nu s_2(a_\nu).
\]
To forbid a return at an additional time, subtract the count with that time required. Induction on the number of forbidden returns preserves divisibility by \(2^{s_2(n)}\) for every exact history. Multiplication across walks gives divisibility by \(2^E\). Dividing the multiplicities of all joint histories by \(2^E\) now gives \(2^{T-E}\) equally likely positions with the required law. Replicating the entire list realizes every positive multiple.
\end{proof}

\clearpage
\opening{The binary expansion and the cost in fair bits}{fairbits}
We can now eliminate both minimizations. Put
\[
 b(h)=\sum_{n\in\mathbf n(h)}\bigl(2n-s_2(n)\bigr).
\]
The first network gives \(h_1=2^{b(2^{64})}\). Applying the same formula to the outputs of the second network gives
\begin{equation}\label{eq:16exact}
 A_{16}=2^{\,b\left(2^{b(2^{64})}\right)} .
\end{equation}
Thus the binary expansion of \(A_{16}\) consists of a single one followed by \(b(h_1)\) zeros. Each wire contributing \(n\) accounts for exactly \(2n-s_2(n)\) of those zeros, including a separate contribution for every repetition of \(n\).

For any single output \(n\) at depth \(h\), the formula implies
\begin{equation}\label{eq:single}
 P(h)\ge2^{2n-s_2(n)}\ge2^n .
\end{equation}
This is the only property of the sampling problem needed to establish the comparison with \(A_{15}\).

\head{The optimal finite sampler}

The cardinality of the sample space and the expected number of fair bits needed to simulate its terminal event have very different scales. In the finite binary decision-tree model of random generation~\cite{knuthyao}, the exact relationship is as follows.

\begin{proposition}\label{prop:mean}
Let a finite binary decision tree read independent fair bits at its internal vertices and return a Boolean value at a leaf. Among trees realizing the law of \(Z_{\mathbf n}\), the minimum expected number of bits read is \(2-2^{1-b}\). A tree realizing that law is optimal precisely when it has height \(b\) and each internal vertex has at most one internal child.
\end{proposition}
\begin{proof}
Padding a tree of height \(h\) to full input length \(h\) gives a uniform representation on \(2^h\) inputs. Theorem~\ref{thm:sample} implies \(h\ge b\). If \(c_r\) is the number of internal vertices at depth \(r\), a path of length \(h\) gives \(c_r\ge1\) for each \(h>r\). The expected cost is
\[
 \sum_{r=0}^{h-1}2^{-r}c_r\ \ge\ 2-2^{1-h}\ \ge\ 2-2^{1-b}.
\]
Equality requires \(h=b\) and a single internal vertex at every depth below \(b\). This is equivalent to the stated branching condition at that height.

Write the target probability as \(k/2^b\) in lowest terms. Compare a uniform \(b\)-bit integer with \(k\), reading the most significant bit first. At each split of the remaining interval, at least one half lies entirely on one side of the threshold. Stop on that half and continue only on the other if needed. This realizes the law and attains the bound. For \(b=0\) a leaf suffices.
\end{proof}

At depth \(h_1\) the minimum is \(2-2/A_{16}\). The integer that counts the smallest uniform space therefore determines the exact deficit of the optimal mean from two.

\clearpage
\opening{The depth supplied by the first network}{networkdepth}

Let \(a=A_{15}\). We will show that the second network has more than \(a\) layers. We first bound the length of the stored history from Section~\ref{n:15}.

\begin{lemma}\label{lem:capacity}
The depth of the second network satisfies \(h_1\ge 2^{2^{2^a}}\).
\end{lemma}
\begin{proof}
Put \(d=2^{32}\), \(C=10^{4d^2}\), and let \(k\) be the maximum allocation request. Since \(339+16q+5q^2\le100(q+1)^2\le10^{4d}\) for \(q=10^d-1\), we have \(|\Sigma|^d\le C\), so \(W\le1+Ck\). For a width \(w\) define
\[
 H(w)=\sum_{r=1}^{R(w)} m_r .
\]
The list of jobs in round \(r\) is independent of \(w\), and \(R\) is nondecreasing. Thus \(H\) is nondecreasing, and the bit length formula gives
\begin{equation}\label{eq:widthbound}
 2^{H(1+Ck)}\ge 2^{H(W)}>a .
\end{equation}

Allow \(e\) expansions of the type list in Section~\ref{n:15} and words of length \(2^e\). Start with an empty stack and a family of environments represented by depth \(m\). If, after \(j\) instructions, one position returns values with the same tag and type throughout this family, a single wire realizes those values by depth \(m+(e+128)j\). The tags refer to \Term{Type 0} and \Term{Type 9}. Outside the family the wire is unrestricted. For a closed request with an empty stack or no numerical result, the constant zero wire suffices. Stack rearrangements reuse the corresponding wires. A function abstraction extends the environment, translates the body in the extended environment and discharges its newest input. Application combines the wires for the function, its domain and codomain, and the argument. The initial type descriptions require at most \(16+e\) layers. An instruction adds at most \(128+r\) layers provided \(16+e\le96+r\). Thus \(r=e\) works uniformly, and \(r=0\) suffices for the fixed language at \(e=32\). Starting in the empty environment, every request of length \(2^e\) has a wire by depth
\[
 L_{\mathrm{net}}(e)=(e+128)2^e .
\]
Since all permitted gates and inputs occur at the next layer, all request wires coexist. In particular, the wire for \(k\) exists without a circuit for comparing the requests.

A fixed program of at most 1,544 instructions maps \(d,k\) to the last expression in~\eqref{eq:widthbound}. It forms \(C\), computes the stopping round using selection, counts the allocated bits and raises two to the resulting power. The translation for this program requires at most \(128\cdot1544=197632\) layers. The numeral for 32 and one exponentiation supply \(d\) by depth 35. The argument \(k\) is available at \(L_{\mathrm{net}}(32)\). The two applications require at most three more layers, giving a depth of at most
\[
 \max\{197632,35,L_{\mathrm{net}}(32)\}+3\le L_{\mathrm{net}}(32)+200000 .
\] Two further exponentiations by base two require six additional layers. The numerical inequality
\[
 (32+128)2^{32}+200006\ \le\ 2^{64}
\]
therefore places an output at least \(2^{2^a}\) in the first network. Equation~\eqref{eq:single} supplies the final exponential.
\end{proof}

\clearpage
\opening{Why the sixteenth integer exceeds the fifteenth}{finalcomparison}
\begin{proposition}\label{prop:lastlink}
The minimum size of the uniform sample space exceeds the integer encoded by the halting history. In symbols, \(A_{16}>A_{15}\).
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:capacity}, the second network has more than \(A_{15}\) layers. It starts with zero and can apply the successor operation once per layer. Every earlier wire remains available. In particular, one wire at the final layer carries the integer \(A_{15}\). Applying~\eqref{eq:single} to this wire gives
\[
                       A_{16}\ge 2^{A_{15}}>A_{15}.\qedhere
\]
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 b/.style={draw=sea!80,fill=pale,inner sep=5pt,minimum height=9mm,align=center,font=\small,text=deep},
 lab/.style={font=\footnotesize,text=sea}]
 \node[b,minimum width=1.1cm] (z) at (0,0) {\(0\)};
 \node[b,minimum width=1.1cm] (u) at (1.95,0) {\(1\)};
 \node[text=deep] at (3.40,0) {\(\cdots\)};
 \node[b,minimum width=1.6cm] (a) at (4.95,0) {\(A_{15}\)};
 \node[b,draw=bronze,fill=sand,minimum width=3.10cm] (m) at (9.20,0) {\(A_{16}>A_{15}\)};
 \draw[flow] (z) -- node[lab,above]{\(+1\)} (u);
 \draw[flow] (u.east) -- (3.00,0);
 \draw[flow] (3.80,0) -- (a.west);
 \draw[trace] (a) -- node[lab,above] {one walk} (m);
 \node[lab,below=3pt of z] {Layer \(0\)};
 \node[lab,below=3pt of u] {Layer \(1\)};
 \node[lab,below=3pt of a] {Layer \(A_{15}\)};
 \node[lab,below=3pt of m] {Uniform sample space};
\end{tikzpicture}
\caption{The network produces every integer up to its depth. The wire for \(A_{15}\) is already present when we compare the two constructions.}\label{fig:depth}
\end{figure}

\head{Proof of Theorem~\ref{main}}
Section~\ref{n:1} gives \(A_1>2^{2^{64}}\). Sections~\ref{n:2}--\ref{n:15} show that each of the next fourteen integers exceeds the result of applying \(F\) to its predecessor. For \(x\ge256\), \(J(x)\ge x^x>x\), so iteration gives \(F(x)>x\). Induction therefore yields \(A_{i+1}>A_i\) for \(i=1,\ldots,14\). Proposition~\ref{prop:lastlink} gives the final inequality. \hfill\(\square\)

\head{The uniform growth estimate}
For completeness, the second network also gives the last case of~\eqref{eq:growth}. The typed program for \(H_r(x,y)\) uses at most 36 instruction positions. Substituting \(x-2\) for \(r\) and \(x\) for \(y\) gives a program for \(J\) within 47 positions. Iteration gives a program for \(F\) within 72 positions. Its translation uses at most \(128\cdot72=9216\) layers.

The program and the numeral \(x\) are built in parallel. One further layer applies the program, using the two type inputs for \(\N\) available at layer zero. Thus for every \(x\) from \(4\) through \(h_1-1\) the application fits within \(\max(9216,x)+1\le h_1\) layers by Lemma~\ref{lem:capacity}. Equation~\eqref{eq:single} bounds the sample size below by \(2^{F(x)}\) throughout that range, which includes the integer defined in Section~\ref{n:15}.

\clearpage
\opening{A machine for the three-color tree problem}{searchmachine}
The machine searches for sequences of the three-color trees defined on p.~\pageref{treepage}. Its input tape is blank. Starting at \(n=1\), it enumerates candidates of length \(n\). When a candidate passes every test the machine discards the current records and begins a new search at length \(n+1\). When it exhausts all candidates at a length, it halts.

\head{Encoding the candidates}
At position \(i=1,\ldots,n\), a record has \(2n+1\) digits. The first selects the size \(m\) by storing \(m-1\) in the range \(0,\ldots,i-1\). The next \(n\) digits are colors in \(\{0,1,2\}\). The last \(n\) are parents. The root has index 0 and parent 0. Vertex \(v>0\) has a parent from \(0,\ldots,v-1\). Read the first \(m\) entries of each list. A path towards the root strictly decreases the vertex index until it reaches 0. Conversely, numbering the vertices of any rooted tree in order of increasing depth gives such a record. Unused digits only repeat some trees in the search.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[plot,x=1cm,y=1cm]
\node[circle,fill=sea,text=white,minimum size=6mm] (a) at (.55,1.22){0};
\node[circle,fill=bronze,text=white,minimum size=6mm] (b) at (-.18,0){1};
\node[circle,fill=sea,text=white,minimum size=6mm] (c) at (1.28,0){2};
\draw[thick] (a)--(b) (a)--(c);
\node[card,minimum width=1.25cm] (size) at (3.4,.62){\(2\)};
\node[card,minimum width=2.35cm] (col) at (5.65,.62){\(0\quad 1\quad 0\)};
\node[card,minimum width=2.35cm] (par) at (8.46,.62){\(0\quad 0\quad 0\)};
\node[detail,above=4pt] at (size.north){\(m-1\)};
\node[detail,above=4pt] at (col.north){colors};
\node[detail,above=4pt] at (par.north){parents};
\draw[flow] (1.7,.62)--(size.west);
\end{tikzpicture}
\caption{A three-vertex record at \(i=n=3\). Vertices 1 and 2 are children of vertex 0. Their meet is 0.}
\end{figure}

\head{Testing a pair}
For an earlier tree of size \(m\) and a later one of size \(b\), enumerate the \(b^m\) maps by counting in base \(b\) on \(m\) digits. When \(b=1\), there is just one map. Reject a map on a color mismatch, two distinct arguments with the same image, or a failure of the meet equation on p.~\pageref{treepage}. For each unordered pair of distinct vertices, compute both meets by the procedure below. Equal arguments satisfy the equation automatically.

To find the meet of \(x,y\), replace the larger index by its parent until the indices coincide. The larger index cannot be an ancestor of the smaller. Each replacement preserves the common ancestors and decreases the sum of the indices. Thus the final vertex is the deepest common ancestor. The tests allow the root of the earlier tree to map below the later root.

\head{Control flow}
One successful map disqualifies a candidate. When all maps for the current pair fail, the machine advances to the next pair. Exhausting the pairs accepts the sequence. A sequence of length one has no pairs to test.

\smallskip
\noindent\hyperref[treecounters]{Counter program, p.~\pageref*{treecounters}}\hfill
\hyperref[treecompiler]{Binary tape, p.~\pageref*{treecompiler}}
\clearpage
\opening{The tree search in counters}{treecounters}
The listing \Term{program.tsv} uses 333 instructions, numbered from 0, with 19 nonnegative counters and a tape of pairs of nonnegative counters. Each pair stores a digit and its maximum. A decrement skips the next instruction on success. At zero it leaves the counter unchanged and proceeds to the next instruction. A call saves the next address. A return either resumes there or skips one further instruction.

\begin{center}
\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.19}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lp{.78\linewidth}@{}}
\toprule
Addresses & Effect\\
\midrule
0--36 & Increase \(n\), reserve \(n\) map digits and initialize \(n\) records of width \(d=2n+1\). Each new digit starts at zero.\\
37--71 & Set the two record addresses and initialize one map digit per source vertex. Each maximum is the target size minus one.\\
72--128 & Compare the colors and check injectivity and both meets.\\
129--153 & Advance the map, pair, sequence or stage. Halt at 153 on overflow of the sequence.\\
154--178 & Add one to a block of digits with carry.\\
179--203 & Follow the larger of two unequal indices to its parent.\\
204--232 & Append a digit, read a digit, seek an address or return home.\\
233--258 & Compare two counters by decrementing them together.\\
259--332 & Add a counter to the accumulator, or replace a counter with the accumulator and clear the accumulator.\\
\bottomrule
\end{tabular*}
\end{center}

\head{Record addresses}
The record at position \(i\) begins at \(a_i=n+(i-1)d\). Color \(v\) has address \(a_i+1+v\) and parent \(v\) has address \(a_i+1+n+v\). The first address past the records is \(l=n+nd\). The pair loop starts at \(a_1,a_2\), increments the second address by \(d\), and at \(l\) advances the first and restarts the second one record later. Reaching \(l\) with the first address certifies the sequence.

\head{Loop invariants}
For a map, the outer vertex loop descends from \(m-1\) to 0. At vertex \(u\) the inner loop descends from \(u-1\) to 0. The meet procedure preserves the two record addresses and both loop indices. The seek procedure moves twice per digit and records its distance. Returning home consumes this distance and restores the array cursor. A read leaves the digit unchanged.

In a block \([b,w)\), carry starts at \(w-1\). It resets each maximal digit to zero until it finds one it can increase. Reaching \(b\) after resetting the entire block reports overflow. This visits all digit strings, including blocks containing digits of radix one. The two uses of this procedure have bounds \([0,m)\) and \([n,l)\). Thus the map and sequence counters occupy disjoint intervals.
\clearpage
\opening{Compiling the counters to two symbols}{treecompiler}
A positive run of ones represents a word. Single zeros separate words. Two zeros separate the address stack from the counters and mark the current array cell. Three consecutive zeros to the left identify the blank region. At an instruction boundary the tape consists of
\[
  \cdots 000\ \underbrace{1^{p+1}\,0\,\cdots\,1^{r+1}}_{\text{current and saved addresses}}\,
  00\ \underbrace{1^{a+1}\,0\,1^{t+1}\,0\,\cdots}_{\text{registers}}\,
  00\ \underbrace{1^{c+1}\,\cdots}_{\text{array from cursor}}\ 000\cdots .
\]
Here \(p\) is the instruction address. The tape between the two double zeros also contains the array cells to the left of the cursor. The accumulator \(a\), temporary counter \(t\) and array cells have one extra bit each. The other 17 registers have two. Turning the first bit of a guarded register into a zero marks it for the common transfer procedure. The first double zero after the address stack now selects that register. Restoring the bit uncovers the array cursor. A transfer touches only the selected word, the accumulator and the temporary counter.

\head{Instruction dispatch}
Scan to the end of the first run and count back, omitting one bit. This selects dispatch state \(p\). Prepending a one advances the address. For a call, also prepend a zero separator and the new address word. A return erases the current word and keeps the separator blank or turns it into a one to skip a step. A forward jump extends the word. A backward jump erases and rewrites it. All address writers share a decreasing chain of states.

\head{Data movement}
To increment, insert a one at the start of the value by copying the preceding tape one place left. To decrement, first test for a second value bit. When present, delete one bit by copying the preceding tape one place right and extend the address once more for the skip. Both copies stop at the left blank region. Moving the cursor right replaces \(00\,1^k\,0\) by \(0\,1^k\,00\), creating a one for a new zero cell when necessary. Moving left reverses the replacement. The boot sequence sets the address and every counter to zero on a blank tape.

\begin{center}
\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lr@{}}
\toprule
State family & States\\
\midrule
Initialization & 60\\
Instruction dispatch & 333\\
Address writers & 331\\
Call separators and backward jumps & \(37+28\)\\
Register, cursor and stack operations, including the final state & 167\\
\midrule
Total & 956\\
\bottomrule
\end{tabular*}
\end{center}

\head{The transition table}
Each row of \Term{machine.tsv} gives a state and its instructions on zero and one. Row 0 starts the machine. Both instructions in row 588 halt. For the marked version, designate row 588 and append 44 unused rows with two halts each.

In \Term{TreeTape.codes}, zero denotes a halt. A move has code \(1+4q+2d+b\), where \(q\) is the destination, \(d=1\) means right and \(b\) is the bit written. \Term{TreeTape.allRows} checks both entries of every row against the control rules.
\clearpage
\opening{Formal verification}{sec:verification}
The formalization uses Lean 4.36.0~\cite{lean}. The numerical definitions, the strict order and the two sampling optima use the standard Lean distribution. The comparison with first-order names uses Mathlib's set-theoretic universe~\cite{mathlib}. The formal statements compare natural numbers directly. The first comparison within the sequence is \Term{NUMBER\_2}\(>\)\Term{NUMBER\_1}.

\head{What is checked}
Lean verifies all 171 strict inequalities among the three comparison numbers and the sixteen constructions. The table refers to \href{https://github.com/mingusb/enormous-numbers/releases/download/lean-sixteen-v1/Enormous-Finite-Numbers-in-Lean-Proofs.zip}{Online Resource~1}, the \href{https://github.com/mingusb/enormous-numbers/tree/3ae53e1d8f72b61b929ff41770213d866b5e9f18/comparisons}{comparison files} and the accompanying Lean supplement.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}l@{}}
\toprule
Result & Lean declaration\\
\midrule
Lower bound for the first entry & \Term{Sixteen.lamp}\\
Comparison with named integers & \Term{Enormous.allNames}\\
Iteration of the naming bound & \Term{Enormous.repeated}\\
One full block at each step & \Term{Sixteen.adjacent}\\
Strict order for every pair & \Term{Sixteen.strict}\\
Tree to population & \Term{Sixteen.populationBound}\\
Lower bound for the history & \Term{Sixteen.historyBound}\\
Direct comparison of 15 and 16 & \Term{FinalPair.direct}\\
Optimal mean for the terminal bit & \Term{ReturnLaw.Fair.meanMinimum}\\
Rayo's formal entry in \Term{ZFSet} & \Term{Duel.Source.faithful}\\
Finite last exits & \Term{Cited.bbbMaximum}\\
Last exits in the language of sets & \Term{SetCoding.runCoding}\\
Tree search on a binary tape & \Term{TreeTape.inTables}\\
\(\mathrm{BBB}(1000)>\mathrm{TREE}(3)\) & \Term{TreeTape.Equivalence.beaverTree}\\
Rayo's number and the tree maximum & \Term{BenchmarkOrder.aboveTree}\\
\(A_1>R\) & \Term{PairwiseNumbers.a1\_r}\\
All 171 pairwise comparisons & \Term{PairwiseNumbers.allTrue}\\
\bottomrule
\end{tabular*}
\end{center}

The theorem \Term{SetCoding.runCoding} identifies the last exits on p.~\pageref{beeppage} with those of the tape machine. Lean proves the existence of the tree maximum on p.~\pageref{treepage} in \Term{TreeExistence.maximum}.

LeanChecker and Lean4Lean~\cite{carneiro} replay the project modules. Nanoda separately checks the exported dependencies of the core results. Its permitted axioms are propositional extensionality, classical choice and quotient soundness. The Mathlib comparison is checked separately from this export. No step requires expanding an integer into its digits.

\head{Definitions and comparisons}
Tracing the dependencies of the sixteen definitions gives 240 ordered pairs of distinct entries to check. No definition uses another entry through its chain of dependencies. Common mathematical operations and representations occur throughout. Deciding whether two constructions use different ideas requires reading the mathematics.

\head{Continuation}
For \(17\le n\le1024\), require \(A_n>A_{n-1}\) and a construction fundamentally different from every preceding one. The comparison proof may use any earlier result. In \Term{Enormous.Challenge.next}, the judgment of novelty is an explicit input. The theorem reduces extension by one position to these two conditions.

\clearpage
\clearpage
\phantomsection\addcontentsline{toc}{section}{Statements and declarations}
\section*{Statements and declarations}
\noindent\textbf{Funding.} The author funded this research personally.\par
\medskip
\noindent\textbf{Competing interests.} The author is the founder of Cognatory, LLC, and declares no other competing interests.\par
\medskip
\noindent\textbf{Author contributions.} Brian Mingus conceived the project and is the sole author.\par
\medskip
\noindent\textbf{Use of artificial intelligence.} The author used OpenAI Codex to develop mathematical arguments, write and check Lean proofs, and draft and revise the manuscript.\par
\medskip
\noindent\textbf{Code and data availability.} \href{https://github.com/mingusb/enormous-numbers/releases/download/lean-sixteen-v1/Enormous-Finite-Numbers-in-Lean-Proofs.zip}{Online Resource~1} contains the Lean definitions and proofs, the dependency analysis, the verification scripts and instructions for reproducing the checks. The accompanying Lean supplement contains the benchmark definitions, proof files and replay instructions.
\medskip

\phantomsection
\end{document}